\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\sphere}{S^{d-1}}

\title{\Large Haar Uniformity Is Not a Local Minimum of Aligned\\ Finite-Negative InfoNCE: A Calibrated Product Repair}
\author{K\"oksal Berkay Denkta\c{s}\\
\small \href{https://orcid.org/0009-0008-9261-1007}{ORCID 0009-0008-9261-1007}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Normalized Haar (uniform) measure \(\sigma\) on the unit sphere \(\sphere\) uniquely minimizes the infinite-negative limit of InfoNCE and is often assumed to remain optimal at finite negative count \(M\)---a claim asserted for \(M=1\) in the ICML~2020 supplement of Wang and Isola. I prove the opposite: for every dimension \(d\ge2\), every finite negative count \(M\ge1\), and every inverse temperature \(\beta>0\), \(\sigma\) is not even a local minimizer of the expected finite-negative InfoNCE loss in the uniform topology on densities. The same instability holds for decoupled log-sum objectives (\(M\ge2\)) and under any rotation-invariant imperfectly aligned positive channel, while at \(M=1\) and \(\beta\le\frac{1}{2}\log 2\) the discrete \(2d\)-vertex cross-polytope beats \(\sigma\) by an explicit \(\Theta(1/d)\) margin in every dimension.

To restore exact finite-\(M\) uniformity without abandoning multi-negative interactions, I construct a calibrated noisy-OR product objective and a damped block-product family whose exact finite-negative population expectations have \(\sigma\) as their unique global minimizer over all Borel probability measures on \(\sphere\). Both objectives satisfy an explicit Gaussian-kernel maximum mean discrepancy stability bound (with prefactor \((1+\lambda_0)^2\) depending on \(d\) only through the Haar partition \(\lambda_0\) in the unclipped branch); the unclipped product matches the asymptotic log-partition through second order at \(\sigma\), while block damping guarantees a uniform positive affinity-derivative floor that prevents gradient vanishing near collapse. Away from perfect alignment, I characterize when marginal Haar optimality survives, contrasting additive saturating alignment (which preserves it) with coupled InfoNCE residuals (which reintroduce concave bias). All main theorems are formally verified in Lean~4, and experiments across spherical optimization, vision pretraining, and dense text retrieval show where finite-negative uniformity repair yields gains and where positive--negative alignment coupling and gradient-cached large batches dominate in practice.
\end{abstract}


\section{Introduction}
\label{sec:intro}

Self-supervised contrastive objectives such as InfoNCE \citep{oord_2018,chen_2020_simclr} map representations onto the unit sphere \(\sphere=\{x\in\R^d:\|x\|_2=1\}\), pulling positive views together while pushing independently drawn negatives apart. Wang and Isola \citep{wang_isola_2020} showed that as the number of negatives \(M\to\infty\), the normalized InfoNCE loss separates into an alignment term and a uniformity term uniquely minimized by the normalized rotation-invariant (Haar) probability measure \(\sigma\) on \(\sphere\). In practice, however, training always operates at a finite negative count \(M\), and the exact population expectation of a finite-negative logarithmic loss differs substantially from its infinite-negative limit \citep{koromilas_2024}.

Throughout the paper, fix \(d\ge2\) and inverse temperature \(\beta>0\) (corresponding to temperature \(\tau=1/\beta\)), and define the spherical affinity kernel
\[
 w_\beta(x,y)=\exp\bigl\{\beta(\langle x,y\rangle-1)\bigr\}\in[e^{-2\beta},1].
\]
When positive pairs are perfectly aligned (\(\langle X,X^+\rangle=1\)) and the anchor \(X\) and \(M\) negatives \(Y_1,\ldots,Y_M\) are drawn independently with replacement from a common Borel probability law \(\mu\) on \(\sphere\), the per-anchor InfoNCE loss is \(-\log\bigl(e^\beta/(e^\beta+\sum_{i=1}^M e^{\beta\langle X,Y_i\rangle})\bigr)\). Its exact finite-negative population expectation is
\begin{equation}
 \mathcal L_{M,\beta}(\mu)
  =\int_{(\sphere)^{M+1}}\log\left(1+\sum_{i=1}^M w_\beta(x,y_i)\right)
       \,d\mu(x)\prod_{i=1}^M d\mu(y_i).
 \label{eq:original}
\end{equation}
No absolute-continuity assumption is placed on \(\mu\); discrete encoders and singular measures compete on equal footing with smooth densities.

Writing \(s_\mu(x)=\int w_\beta(x,y)\,d\mu(y)\), the conditional law of large numbers and bounded convergence give the asymptotic mean-partition limit
\begin{equation}
 \lim_{M\to\infty}\big[\mathcal L_{M,\beta}(\mu)-\log M\big]
       =\int\log s_\mu(x)\,d\mu(x),
 \label{eq:limit}
\end{equation}
whose unique minimizer is \(\sigma\) \citep{wang_isola_2020}. By contrast, the finite-negative regime behaves differently. Theorem~1 of Wang and Isola's official ICML~2020 supplement (also Theorem~2 in Appendix~A.2 of arXiv:2005.10242v10 \citep{wang_isola_2020,wang_isola_2022}) asserts that for \(M=1\) and any \(\tau>0\), perfectly aligned uniform encoders minimize \(\mathcal L_{1,\beta}\), appealing to complete monotonicity of \(-\frac{d}{dt}\log(1+e^{-at})\) (\(a=\beta/2\)). That derivative is not completely monotone—its third derivative at zero is \(a^4/8>0\), whereas complete monotonicity requires its third derivative to be nonpositive—and indeed in every dimension \(d\ge2\) at \(\beta\le\frac{1}{2}\log 2\), the uniform \(2d\)-point law on the cross-polytope \(\{\pm e_1,\ldots,\pm e_d\}\) achieves strictly lower loss than Haar measure (Theorem~\ref{thm:cp}). More recently, Koromilas et al.~\citep{koromilas_2024} explicitly flagged the non-asymptotic optima of expected finite-negative logarithmic losses as unknown (Tables~1--2 and Section~8 of \citep{koromilas_2024}).

This paper establishes two complementary sets of results summarized in Table~\ref{tab:overview}. First (Section~\ref{orig:section}), Theorem~\ref{orig:main} proves that \(\sigma\) is never a local minimizer of \(\mathcal L_{M,\beta}\) at \emph{any} finite \(M\ge1\), \(d\ge2\), or \(\beta>0\), even in the uniform topology on continuous densities. Expanding \(\mathcal L_{M,\beta}((1+tf)\sigma)\) as a polynomial in \(t\), the first variation vanishes by rotation invariance, and the quadratic term splits into an anchor--negative bilinear form \(MQ_1(f)\) plus a negative--negative form \(\binom{M}{2}Q_2(f)\). A Frullani integral representation shows \(Q_2(f)\le 0\), while a finite cyclic-grid obstruction (Lemma~\ref{orig:grid}) proves that \(Q_1(f)\) must take strictly negative values: nonnegativity on all zero-sum grid vectors would force an analytic continuation of the conditional kernel to grow quadratically, contradicting its linear upper bound. Smoothing the resulting discrete signed measure with spherical caps produces the continuous perturbation \(f\). Theorem~\ref{thm:cp} complements this qualitative instability with an exact \(\Theta(1/d)\) cross-polytope gap for \(M=1\) in every dimension \(d\ge2\), and Theorem~\ref{thm:extensions} extends strict local instability verbatim to decoupled finite-negative DHEL (\(M\ge2\)) and to rotation-invariant imperfectly aligned positive channels.

Second (Section~\ref{sec:repair}), Theorem~\ref{thm:repair} repairs the finite-\(M\) objective without abandoning within-batch negative interactions or increasing the negative count. For \(M\ge2\), calibrating a single noisy-OR product against the uniform mean affinity \(s_0=\int w_\beta(x,y)\,d\sigma(y)\) (with reference partition \(\lambda_0=Ms_0\)) makes its conditional expectation factor explicitly. Combining a positive-kernel reciprocal bound (Lemma~\ref{lem:reciprocal}) with a global supporting tangent in reciprocal coordinates (Lemma~\ref{lem:scalar-support}) proves that \(\sigma\) is the unique global population minimizer over all Borel probability measures, while preserving the natural sample-loss bounds, coordinatewise monotonicity, \(1\)-Lipschitz log-affinity geometry, \(O(M)\) evaluation, and second-order contact with \(\log(1+Ms_\mu(x))\) at \(\sigma\) whenever \(\lambda_0\ge 1/M\) (Proposition~\ref{prop:contact}). Strengthening Lemma~\ref{lem:scalar-support} quadratically yields an explicit Gaussian-kernel MMD stability bound (Theorem~\ref{thm:stability}), whose prefactor simplifies to \((1+\lambda_0)^2\) in the calibrated branch \(\lambda_0\ge 1/M\), depending on \(d\) only through \(\lambda_0\). Partitioning \(M=Bm\) negatives into \(B\) damped calibrated blocks of size \(m\ge2\) (Corollary~\ref{cor:block} and Proposition~\ref{prop:damped}) preserves all population and MMD guarantees while maintaining a uniform positive affinity-derivative floor that restores linear repulsion near collapse. Theorem~\ref{thm:hybrids} then characterizes exactly which joint and marginal guarantees survive when linear positive alignment is replaced by saturating logistic alignment or a nonnegative coupled InfoNCE residual.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Objective (\(M\) iid negatives) & Interaction & Finite-\(M\) Haar min.? & Quantitative / imperfect-alignment behavior \\
\midrule
InfoNCE \(\mathcal L_{M,\beta}\) \eqref{eq:original} & Log-sum & \textbf{No} (Thm.~\ref{orig:main}) & \(\Theta(1/d)\) gap at \(M=1\) (Thm.~\ref{thm:cp}) \\
DHEL \(\mathcal L^{\mathrm{DHEL}}_{M,\beta}\) \eqref{eq:dhel} & Decoupled log-sum & \textbf{No} (Thm.~\ref{thm:extensions}) & Unstable for all \(M\ge2\) \\
KCL \citep{koromilas_2024} & Pairwise sum & Yes (unique global) & Exact MMD\(^2\); no batch coupling \\
Calibrated \(\mathcal L^{\mathrm{prod}}_{M,\beta}\) \eqref{eq:pop-prod} & Single product & \textbf{Yes} (Thm.~\ref{thm:repair}) & MMD\(^2\) stab.\ (Thm.~\ref{thm:stability}); depth \(M-1\) \\
Damped block (Prop.~\ref{prop:damped}) & Block product & \textbf{Yes} (Prop.~\ref{prop:damped}) & MMD\(^2\) stab.; uniform deriv.\ floor \\
Sat./Res.\ hybrids (Thm.~\ref{thm:hybrids}) & Align.\ + block & \textbf{Yes} (joint) & Imperfect align.: yes (sat.) / no (res.) \\
\bottomrule
\end{tabular}
\caption{Overview of finite-\(M\) population contrastive objectives on \(\sphere\) under \(M\) independent negative draws.}
\label{tab:overview}
\end{table}

Section~\ref{sec:experiments} evaluates these predictions empirically across spherical optimization, near-collapse diagnostics, visual pretraining on CIFAR-100, and dense text retrieval on MS~MARCO. Section~\ref{sec:related} situates the results within the contrastive-learning and potential-theory literature, Section~\ref{sec:formal} documents the Lean~4.36.0 formalization and theorem mapping, Section~\ref{sec:scope} summarizes scope and open questions, and Appendix~\ref{app:exp} records experimental protocols and reproducibility details.

\section{Instability of the original finite-negative objective}
\label{orig:section}

The first main result concerns the exact population expectation \eqref{eq:original} at any fixed finite negative count \(M\ge1\).

\begin{theorem}[Strict local instability]\label{orig:main}
For every integer \(d\ge2\), every integer \(M\ge1\), every \(\beta>0\), and every \(\varepsilon>0\), there exists a continuous function \(f:\sphere\to\R\) with \(\int f\,d\sigma=0\), \(\|f\|_\infty<\varepsilon\), and \(1+f>0\) on \(\sphere\), such that
\[
 \mathcal L_{M,\beta}((1+f)\sigma) < \mathcal L_{M,\beta}(\sigma).
\]
In particular, the uniform law \(\sigma\) is not a local minimizer even in the uniform topology on probability densities, and therefore not in total variation.
\end{theorem}

Before proving Theorem~\ref{orig:main} in full generality, an explicit family of discrete configurations in every dimension \(d\ge2\) demonstrates both why Haar optimality fails quantitatively and why an arbitrary-order obstruction is needed for large \(\beta\).

\begin{theorem}[Exact \(d\)-dimensional cross-polytope gap]\label{thm:cp}
For every integer \(d\ge2\) and every \(\beta\in(0,\frac{1}{2}\log 2]\), let \(\mu_{\mathrm{CP}_d}\) be the uniform probability law on the \(2d\) signed standard basis vectors \(\{\pm e_1,\ldots,\pm e_d\}\subset\sphere\). Then
\[
 \mathcal L_{1,\beta}(\mu_{\mathrm{CP}_d})+\frac{(d-1)\beta^4}{432\,d(d+2)}
 \le \mathcal L_{1,\beta}(\sigma).
\]
In particular, at \(d=2\) and \(\beta=\frac{1}{2}\log 2\), the measurable encoder mapping four equal arcs of \(S^1\) to \(\{(\pm1,0),(0,\pm1)\}\) achieves perfect alignment under identical positive pairs yet strictly beats the identity encoder by at least \(\beta^4/3456\).
\end{theorem}

\begin{proof}
Under \(\mu_{\mathrm{CP}_d}\), the inner product \(T=\langle X,Y\rangle\) takes values \(1\), \(-1\), and \(0\) with probabilities \(1/(2d)\), \(1/(2d)\), and \((d-1)/d\), so its first three moments are \((0,1/d,0)\) and \(T^2(1-T^2)=0\) almost surely. By \(O(d)\)-invariance of \(\sigma\), the Haar inner product \(\langle X,Y\rangle\) has the same distribution as the first coordinate \(Y_1\) of \(Y\sim\sigma\). Reflection of the first coordinate yields \(\E_\sigma[Y_1]=\E_\sigma[Y_1^3]=0\), while coordinate symmetry and \(\sum_{i=1}^d Y_i^2=1\) give \(\E_\sigma[Y_1^2]=1/d\). To find \(\E_\sigma[Y_1^4]\), rotating \(e_1\) to \((e_1+e_2)/\sqrt{2}\) gives
\[
 \E_\sigma[Y_1^4]=\frac{1}{4}\E_\sigma[(Y_1+Y_2)^4]
 =\frac{1}{2}\E_\sigma[Y_1^4]+\frac{3}{2}\E_\sigma[Y_1^2Y_2^2],
\]
since odd mixed moments vanish by sign reflection; hence \(\E_\sigma[Y_1^2Y_2^2]=\frac{1}{3}\E_\sigma[Y_1^4]\). Expanding \(1=\E_\sigma[(\sum_{i=1}^d Y_i^2)^2]=d\E_\sigma[Y_1^4]+d(d-1)\E_\sigma[Y_1^2Y_2^2]\) yields \(\E_\sigma[Y_1^4]=3/[d(d+2)]\), so
\[
 \E_\sigma\bigl[Y_1^2(1-Y_1^2)\bigr]=\frac{1}{d}-\frac{3}{d(d+2)}=\frac{d-1}{d(d+2)}.
\]

Now write \(h(t)=\log(1+e^{\beta(t-1)})\) and \(p(t)=e^{\beta(t-1)}/(1+e^{\beta(t-1)})\). Since \(e^{2\beta}\le 2\), one has \(1/3\le p(t)\le 1/2\) on \([-1,1]\), so \(p(t)(1-p(t))\ge\frac{1}{3}\cdot\frac{1}{2}=\frac{1}{6}\) and \(1-6p(t)(1-p(t))\le -\frac{1}{3}\), giving
\[
 h^{(4)}(t)=\beta^4 p(t)(1-p(t))\bigl(1-6p(t)+6p(t)^2\bigr)\le -\frac{\beta^4}{18}
\]
everywhere on \([-1,1]\). Let \(P_3\) be the cubic Hermite interpolant matching \(h\) at \(-1,0,1\) and \(h'\) at \(0\). By the Hermite remainder formula,
\[
 h(t)-P_3(t)=\frac{(t+1)t^2(t-1)}{4!}\,h^{(4)}(\xi_t)\ge \frac{\beta^4}{432}\,t^2(1-t^2)\ge 0
\]
on \([-1,1]\), with strict inequality away from \(\{-1,0,1\}\) (Figure~\ref{fig:counterexample}a). Because \(\mu_{\mathrm{CP}_d}\) and \(\sigma\) share the first three moments \((0,1/d,0)\) of \(\langle X,Y\rangle\), they assign \(P_3\) the same expectation, whereas \(t^2(1-t^2)\) integrates to \(0\) under \(\mu_{\mathrm{CP}_d}\) and to \((d-1)/[d(d+2)]\) under \(\sigma\). Integrating the pointwise inequality proves the claimed gap.
\end{proof}

As \(\beta\) increases past \(\beta\approx 1.4\), however, the fourth harmonic turns positive and the first negative zonal mode of \(h(\cos\theta)\) shifts to higher frequency (Figure~\ref{fig:counterexample}b), so no single low-degree configuration works for every \(\beta\).

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
    name=leftplot,
    width=0.44\textwidth,
    height=4.8cm,
    xlabel={Inner product $t = \langle x, y\rangle$},
    ylabel={Gap $(h(t) - P_3(t)) \times 10^5$},
    xmin=-1.05, xmax=1.05,
    ymin=-0.15, ymax=2.05,
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(a) Hermite gap ($M=1$, $\beta = \frac{1}{2}\log 2$)}
]
\addplot[thick, blue!70!black, smooth] coordinates {
(-1.00,0.000) (-0.95,0.550) (-0.90,0.966) (-0.85,1.262) (-0.80,1.455)
(-0.75,1.559) (-0.70,1.588) (-0.65,1.555) (-0.60,1.473) (-0.55,1.352)
(-0.50,1.205) (-0.45,1.041) (-0.40,0.869) (-0.35,0.697) (-0.30,0.532)
(-0.25,0.382) (-0.20,0.251) (-0.15,0.144) (-0.10,0.065) (-0.05,0.016)
(0.00,0.000) (0.05,0.017) (0.10,0.066) (0.15,0.146) (0.20,0.256)
(0.25,0.392) (0.30,0.549) (0.35,0.722) (0.40,0.904) (0.45,1.089)
(0.50,1.267) (0.55,1.428) (0.60,1.563) (0.65,1.658) (0.70,1.702)
(0.75,1.679) (0.80,1.575) (0.85,1.373) (0.90,1.056) (0.95,0.605)
(1.00,0.000)
};
\addplot[only marks, mark=*, mark size=2.2pt, red!75!black] coordinates {(-1,0) (0,0) (1,0)};
\addplot[dashed, gray!70] coordinates {(-1.05,0) (1.05,0)};
\node[font=\scriptsize, red!75!black, anchor=south west] at (axis cs:-0.96,0.08) {dot-product nodes};
\end{axis}

\begin{axis}[
    at={(leftplot.east)},
    anchor=west,
    xshift=1.65cm,
    width=0.44\textwidth,
    height=4.8cm,
    xlabel={Harmonic order $k$},
    ylabel={Fourier mode $c_k(\beta) \times 10^4$},
    xmin=3.5, xmax=8.5,
    ymin=-5.2, ymax=11.0,
    xtick={4,5,6,7,8},
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(b) Negative modes of $h(\cos\theta)$ on $S^1$ ($M=1$)},
    legend style={font=\scriptsize, at={(0.98,0.97)}, anchor=north east, fill=white, fill opacity=0.85}
]
\addplot[dashed, black!70, forget plot] coordinates {(3.5,0) (8.5,0)};
\addplot[thick, blue!70!black, mark=*, mark size=1.8pt] coordinates {
(4,-0.973) (5,-0.292) (6,-0.007) (7,0.004) (8,0.000)
};
\addlegendentry{$\beta=1$}
\addplot[thick, red!75!black, mark=square*, mark size=1.8pt] coordinates {
(4,9.571) (5,-2.709) (6,-1.010) (7,-0.090) (8,0.031)
};
\addlegendentry{$\beta=2$}
\addplot[thick, teal!75!black, mark=triangle*, mark size=2.2pt] coordinates {
(6,4.960) (7,-4.276) (8,-3.158)
};
\addlegendentry{$\beta=5$}
\end{axis}
\end{tikzpicture}
\caption{Why Haar uniformity fails for finite-negative InfoNCE.
(a)~At $M=1$ and $\beta=\frac{1}{2}\log 2$, the difference $h(t)-P_3(t)$ between $h(t)=\log(1+e^{\beta(t-1)})$ and its cubic Hermite interpolant at $t\in\{-1,0,1\}$ (red dots) vanishes on the support of the four-point cross-polytope dot-product law and is strictly positive everywhere else on $[-1,1]$, where Haar measure puts mass.
(b)~As $\beta$ grows, the first strictly negative Fourier cosine coefficient $c_k(\beta)=\frac{1}{\pi}\int_0^\pi h(\cos\theta)\cos(k\theta)\,d\theta$ shifts to higher frequency ($k=4$ at $\beta=1$, $k=5$ at $\beta=2$, $k=7$ at $\beta=5$; large positive modes for $\beta=5$ at $k=4,5$ lie above the plotted window). No single low-degree polytope works for every $\beta$, which is why Theorem~\ref{orig:main} uses the arbitrary-order cyclic-grid obstruction of Lemma~\ref{orig:grid}.}
\label{fig:counterexample}
\end{figure}

The general obstruction in Lemma~\ref{orig:grid} captures this shifting negative mode at all temperatures and negative counts. Heuristically, if a zonal kernel \(K(\cos\theta)\) on the circle had nonnegative Fourier cosine coefficients \(c_k\ge 0\) for all \(k\ge 1\) with \(c_2>0\), then analytic continuation to imaginary angles \(\theta=iu\) would replace \(\cos(k\theta)\) with \(\cosh(ku)\), forcing \(K(\cosh u)\) to grow at least like \(c_2\cosh(2u)\sim 2c_2(\cosh u)^2\) and contradicting a linear upper bound \(K(t)\le A+Bt\). The proof below extracts this exact contradiction using finite cyclic grids and high-order finite differences, without invoking a spherical harmonic expansion.

\begin{lemma}[Cyclic-grid obstruction]\label{orig:grid}
Let \(K:\R\to\R\) be real analytic, with even part \(K_e(t)=(K(t)+K(-t))/2\) strictly increasing on \([0,1]\). Suppose \(K(t)\le A+Bt\) for all \(t\ge1\) and some real constants \(A,B\). Then there exist an integer \(N\ge12\) divisible by \(12\) and a real vector \(a=(a_0,\ldots,a_{N-1})\) such that
\[
 \sum_{i=0}^{N-1} a_i=0,\qquad
 \sum_{i,j=0}^{N-1} a_i a_j K\!\left(\cos\frac{2\pi(i-j)}{N}\right)<0.
\]
\end{lemma}

\begin{proof}
Suppose for contradiction that every such grid quadratic form is nonnegative on the subspace of zero-sum vectors. Put \(h(\theta)=K(\cos\theta)\), \(N=12m\) with \(m\ge1\), \(b=2\pi/N\), and consider the normalized second-harmonic eigenvalue
\[
 c_N=\frac{1}{N}\sum_{j=0}^{N-1} h(jb)\cos(2jb).
\]
Since \(N\) is even, pairing each index \(j\) with its antipode \(j+N/2\pmod N\) replaces \(K(\cos(jb))\) by \(K_e(\cos(jb))=K_e(|\cos(jb)|)\). Because \(\cos(2jb)=2\cos^2(jb)-1\) has zero average over the grid, subtracting \(K_e(1/\sqrt{2})\) gives
\[
 c_N=\frac{1}{N}\sum_{j=0}^{N-1}
 \bigl[K_e(|\cos(jb)|)-K_e(1/\sqrt{2})\bigr]\bigl[2\cos^2(jb)-1\bigr].
\]
Both bracketed factors have the same sign as \(|\cos(jb)|-1/\sqrt{2}\) because \(K_e\) is increasing on \([0,1]\), so every summand is nonnegative. For the \(m=N/12\) indices \(0\le j<m\), the angle satisfies \(0\le jb<\pi/6\), hence \(\cos(jb)>\sqrt{3}/2\) and \(2\cos^2(jb)-1>1/2\). Restricting the sum to \(0\le j<m\) yields the uniform lower bound
\[
 c_N\ge \frac{m}{N}\bigl[K_e(\sqrt{3}/2)-K_e(1/\sqrt{2})\bigr]\cdot\frac{1}{2}
 =\delta:=\frac{K_e(\sqrt{3}/2)-K_e(1/\sqrt{2})}{24}>0.
\]

The real symmetric circulant matrix \(H_{ij}=h((i-j)b)\) has the zero-sum, mutually orthogonal eigenvectors \(u_j=\cos(2jb)\) and \(v_j=\sin(2jb)\), both of squared Euclidean norm \(N/2\) and eigenvalue \(Nc_N\) (by the cosine addition formula, orthogonality of roots of unity, and evenness of \(h\), which makes the sine sum vanish). For any real zero-sum vector \(a\), decompose \(a=\operatorname{proj}_{u,v}a+r\) into its orthogonal projection onto \(\operatorname{span}\{u,v\}\) and residual \(r\). Then \(r\) also has zero coordinate sum and satisfies \((\operatorname{proj}_{u,v}a)^\mathsf T H r=0\). The assumed nonnegativity \(r^\mathsf T H r\ge 0\) gives
\begin{equation}\label{orig:grid-bound-eq}
 a^\mathsf T H a\ge Nc_N\|\operatorname{proj}_{u,v}a\|_2^2
 =Nc_N\frac{(a\cdot u)^2+(a\cdot v)^2}{N/2}
 =2c_N\left|\sum_{j=0}^{N-1} a_j e^{2ijb}\right|^2.
\end{equation}

Fix an integer \(n\ge1\), choose \(N=12m>n\), and take the zero-sum finite-difference vector \(a_j=(-1)^j\binom{n}{j}\) for \(0\le j\le n\) and \(a_j=0\) otherwise. By the binomial theorem, the modulus on the right-hand side of \eqref{orig:grid-bound-eq} is \(|(1-e^{2ib})^n|=|1-e^{2ib}|^n\), so its square is \(|1-e^{2ib}|^{2n}\). On the left-hand side, taking \(n\) forward differences of monomials gives the elementary identities
\[
 \sum_{j=0}^n(-1)^j\binom{n}{j}j^k=0\quad(0\le k<n),\qquad
 \sum_{j=0}^n(-1)^j\binom{n}{j}j^n=(-1)^n n!.
\]
Expand \(h((i-j)b)=\sum_{k=0}^{2n}\frac{h^{(k)}(0)}{k!}(i-j)^k b^k + o(b^{2n})\) as \(b\to0\). For \(k<2n\), every term in the binomial expansion of \((i-j)^k\) has either \(i\)-degree or \(j\)-degree strictly less than \(n\), so its double sum against \(a_i a_j\) vanishes. At \(k=2n\), only \(\binom{2n}{n}i^n(-j)^n\) survives, and its double sum is
\[
 \binom{2n}{n}\left(\sum_{i=0}^n a_i i^n\right)\left((-1)^n\sum_{j=0}^n a_j j^n\right)
 =\binom{2n}{n}\bigl((-1)^n n!\bigr)\bigl(n!\bigr)=(-1)^n(2n)!.
\]
The factor \((2n)!\) cancels the denominator of the Taylor coefficient \(h^{(2n)}(0)/(2n)!\). Since only \((n+1)^2\) pairs \((i,j)\) are nonzero for fixed \(n\), the remainders sum to \(o(b^{2n})\), giving
\[
 a^\mathsf T H a=(-1)^n b^{2n}h^{(2n)}(0)+o(b^{2n}).
\]
Since \(|1-e^{2ib}|/b\to 2\) as \(b\to0\), one has \(|1-e^{2ib}|^{2n}/b^{2n}\to 4^n\). Dividing \eqref{orig:grid-bound-eq} by \(b^{2n}\) and using \(c_N\ge\delta\) while sending \(m\to\infty\) yields
\begin{equation}\label{orig:jet-bound}
 (-1)^n h^{(2n)}(0)\ge 2\delta\,4^n\qquad(n\ge1).
\end{equation}

Now define the entire function \(C(z)=\sum_{k=0}^\infty z^k/(2k)!\) and the real-analytic composition \(F(z)=K(C(z))\) on \(\R\). Then \(C(-\theta^2)=\cos\theta\), \(C(u^2)=\cosh u\), and \(h(\theta)=F(-\theta^2)\). Expanding \(F(-\theta^2)=\sum_{n=0}^\infty \frac{F^{(n)}(0)}{n!}(-1)^n\theta^{2n}\) and matching coefficients of \(\theta^{2n}\) with the Taylor series of \(h(\theta)\) gives
\[
 \frac{F^{(n)}(0)}{n!}=\frac{(-1)^n h^{(2n)}(0)}{(2n)!}\ge\frac{2\delta\,4^n}{(2n)!}\qquad(n\ge1)
\]
by \eqref{orig:jet-bound}. Hence the real-analytic function \(J(z)=F(z)-2\delta C(4z)\) satisfies \(J^{(n)}(0)\ge0\) for every \(n\ge1\).

Nonnegativity of all positive-order derivatives propagates along \([0,\infty)\) by analyticity: at any point \(z_0\ge0\) where \(J^{(k)}(z_0)\ge0\) for all \(k\ge1\), termwise differentiation of the convergent power series of \(J\) within its radius of convergence \(r>0\) gives
\[
 J^{(k)}(z_0+s)=\sum_{j=0}^\infty J^{(k+j)}(z_0)\frac{s^j}{j!}\ge0\qquad(k\ge1,\ 0\le s<r).
\]
The set of right endpoints \(R\ge0\) such that \(J^{(k)}\ge0\) on \([0,R]\) for every \(k\ge1\) is closed in \([0,\infty)\) by continuity of each derivative; if its supremum were finite, the power series at that supremum would extend the interval strictly further. Thus \(J'(z)\ge0\) for all \(z\ge0\), and in particular \(J(z)\ge J(0)\).

Finally, for \(z\ge0\), setting \(z=u^2\) in \(\cosh(2u)=2\cosh^2 u-1\) yields \(C(4z)=2C(z)^2-1\), while \(C(z)\ge 1+z/2\to\infty\) as \(z\to\infty\). Since \(C(z)\ge1\), the inequality \(J(z)\ge J(0)\) and the linear hypothesis on \(K\) give
\[
 J(0)+2\delta\bigl(2C(z)^2-1\bigr)\le K(C(z))\le A+BC(z)
\]
for all \(z\ge0\). As \(z\to\infty\), the left-hand side grows quadratically in \(C(z)\) with leading coefficient \(4\delta>0\), whereas the right-hand side is linear in \(C(z)\), a contradiction.
\end{proof}

\begin{lemma}[Conditional kernel]\label{orig:kernel}
Fix \(M\ge1\) and \(\beta>0\). Let \(Y_2,\ldots,Y_M\) be independent with law \(\sigma\), let \(e\in\sphere\) be a fixed unit vector, and define
\[
 A_*=1+\sum_{i=2}^M w_\beta(e,Y_i),\qquad
 K(t)=\E\log\bigl(A_*+e^{\beta(t-1)}\bigr).
\]
Then \(K\) satisfies the hypotheses of Lemma~\ref{orig:grid}. Moreover, conditional on an anchor \(x\in\sphere\) and one negative \(y\in\sphere\), the original log loss with the remaining \(M-1\) negatives drawn independently from \(\sigma\) has expectation \(K(\langle x,y\rangle)\):
\[
 \int\log\!\left(1+w_\beta(x,y)+\sum_{i=2}^M w_\beta(x,y_i)\right)\prod_{i=2}^M d\sigma(y_i)
 =K(\langle x,y\rangle).
\]
\end{lemma}

\begin{proof}
Rotation invariance of \(\sigma\) makes the law of \((w_\beta(x,Y_2),\ldots,w_\beta(x,Y_M))\) independent of \(x\in\sphere\), establishing the conditional identity. The random variable \(A_*\) takes values in \([1,M]\) (with the empty sum \(A_*=1\) when \(M=1\)).

For real analyticity at any \(t_0\in\R\), put \(q=e^{\beta(t_0-1)}>0\). For small real or complex increments \(u\),
\[
 \log\bigl(A_*+qe^{\beta u}\bigr)
 =\log(A_*+q)+\sum_{j=1}^\infty \frac{(-1)^{j+1}}{j}
  \left(\frac{q}{A_*+q}\bigl(e^{\beta u}-1\bigr)\right)^j.
\]
Choosing the disk radius so that \(|e^{\beta u}-1|<1/2\), the factor \(|q/(A_*+q)|<1\) ensures uniform absolute convergence in both \(u\) and \(A_*\in[1,M]\). Termwise expectation and local uniform convergence therefore produce an analytic extension of \(K\) near \(t_0\).

For real \(t\), adding the logarithms at \(t\) and \(-t\) gives
\[
 K(t)+K(-t)=\E\log\bigl(A_*^2+e^{-2\beta}+2A_* e^{-\beta}\cosh(\beta t)\bigr),
\]
which is strictly increasing on \([0,1]\) because \(\cosh\) is strictly increasing on \([0,\infty)\) and \(A_*\ge1\). Finally, for \(t\ge1\) one has \(A_*+e^{\beta(t-1)}\le (M+1)e^{\beta(t-1)}\); taking logarithms and expectations yields the linear upper bound \(K(t)\le \log(M+1)-\beta+\beta t\).
\end{proof}

\begin{lemma}[Spherical descent direction]\label{orig:smoothing}
For the conditional kernel \(K\) of Lemma~\ref{orig:kernel}, there exists a continuous mean-zero function \(f:\sphere\to\R\) such that
\[
 Q_1(f):=\iint K(\langle x,y\rangle)f(x)f(y)\,d\sigma(x)\,d\sigma(y)<0.
\]
\end{lemma}

\begin{proof}
Take the integer \(N\) and zero-sum vector \(a=(a_0,\ldots,a_{N-1})\) supplied by Lemma~\ref{orig:grid}, and embed the \(N\)-cycle into the first two coordinates of \(\R^d\) as unit vectors \(p_i=(\cos(2\pi i/N),\sin(2\pi i/N),0,\ldots,0)\), so \(\langle p_i,p_j\rangle=\cos(2\pi(i-j)/N)\). To replace the discrete signed measure \(\sum_i a_i\delta_{p_i}\) by continuous densities, write \(u_+=\max(u,0)\) for the positive part of a real number \(u\) and set, for \(r>0\),
\[
 b_{i,r}(x)=\frac{(r-\|x-p_i\|)_+}{\int (r-\|z-p_i\|)_+\,d\sigma(z)},\qquad
 f_r(x)=\sum_{i=0}^{N-1} a_i b_{i,r}(x).
\]
Every denominator is strictly positive: by rotation invariance and transitivity on the compact sphere, finitely many rotates of any nonempty open cap cover \(\sphere\), so every nonempty open cap has positive \(\sigma\)-measure. Each bump \(b_{i,r}\) is continuous, nonnegative, integrates to \(1\), and is supported in the ball of radius \(r\) around \(p_i\); hence \(f_r\) is continuous and mean-zero. By uniform continuity of \((x,y)\mapsto K(\langle x,y\rangle)\) on \(\sphere\times\sphere\),
\[
 \iint K(\langle x,y\rangle)b_{i,r}(x)b_{j,r}(y)\,d\sigma(x)\,d\sigma(y)
 \longrightarrow K(\langle p_i,p_j\rangle)\qquad(r\downarrow 0).
\]
Multiplying by \(a_i a_j\) and summing over \(i,j\) converges to the strictly negative grid quadratic form as \(r\downarrow0\), so \(f=f_r\) satisfies \(Q_1(f)<0\) for all sufficiently small \(r>0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orig:main}]
Let \(f:\sphere\to\R\) be the continuous mean-zero function from Lemma~\ref{orig:smoothing}, and put \(\mu_t=(1+tf)\sigma\). For sufficiently small \(|t|\), the density \(1+tf\) is strictly positive and \(\mu_t\) is a Borel probability measure. Writing \(B(x_0,\ldots,x_M)=\log\bigl(1+\sum_{i=1}^M w_\beta(x_0,x_i)\bigr)\), the population expectation
\[
 \mathcal L_{M,\beta}(\mu_t)
 =\int B(x_0,\ldots,x_M)\prod_{i=0}^M (1+tf(x_i))\,\prod_{i=0}^M d\sigma(x_i)
\]
is an exact polynomial in \(t\) of degree at most \(M+1\).

The linear coefficient vanishes: fixing any single coordinate and integrating out the remaining \(M\) coordinates yields a constant by joint rotation invariance of \(B\) and \(\sigma\), which integrates to zero against \(f\). Expanding the multilinear product \(\prod_{i=0}^M(1+tf(x_i))\) over distinct coordinate pairs yields the quadratic coefficient
\[
 M Q_1(f)+\binom{M}{2}Q_2(f),
\]
where the \(M\) anchor--negative pairs \(\{0,j\}\) each contribute \(Q_1(f)\) by Lemma~\ref{orig:kernel} and permutation symmetry of the iid negative slots, and the \(\binom{M}{2}\) negative--negative pairs \(\{i,j\}\) (\(1\le i<j\le M\)) each contribute
\[
 Q_2(f):=\int B(x_0,\ldots,x_M)f(x_1)f(x_2)\,\prod_{i=0}^M d\sigma(x_i)
\]
(omitted when \(M=1\)).

I now show that \(Q_2(f)\le0\) for \(M\ge2\). Fix the anchor \(x_0\) and the remaining \(M-2\) negatives \(x_3,\ldots,x_M\), and abbreviate \(c=1+\sum_{i=3}^M w_\beta(x_0,x_i)\ge1\) and \(w(y)=w_\beta(x_0,y)\). Using the Frullani integral identity
\[
 \log u=\int_0^\infty \frac{e^{-s}-e^{-su}}{s}\,ds\qquad(u>0),
\]
which follows by differentiating under the integral sign on compact positive intervals and checking \(u=1\), note that \(u=c+w(y)+w(z)\) lies in \([1,M+1]\). On this range \((e^{-s}-e^{-su})/s\) is bounded uniformly near \(s=0\) and decays exponentially as \(s\to\infty\). Since \(f\) is bounded, Fubini's theorem applies. The \(e^{-s}\) term integrates to zero because \(\int f\,d\sigma=0\), and factoring \(e^{-s(c+w(y)+w(z))}=e^{-sc}e^{-sw(y)}e^{-sw(z)}\) gives
\[
 \iint \log\bigl(c+w(y)+w(z)\bigr)f(y)f(z)\,d\sigma(y)\,d\sigma(z)
 =-\int_0^\infty \frac{e^{-sc}}{s}\left(\int e^{-sw(y)}f(y)\,d\sigma(y)\right)^2 ds\le0.
\]
Averaging over \(x_0,x_3,\ldots,x_M\) establishes \(Q_2(f)\le0\).

Because \(Q_1(f)<0\) and \(Q_2(f)\le0\), the quadratic coefficient \(MQ_1(f)+\binom{M}{2}Q_2(f)\) is strictly negative while the linear coefficient vanishes. Hence \(\mathcal L_{M,\beta}(\mu_t)<\mathcal L_{M,\beta}(\sigma)\) for all sufficiently small nonzero \(t\). Shrinking \(|t|\) further ensures \(1+tf>0\) and \(\|tf\|_\infty<\varepsilon\). Relabeling \(tf\) as \(f\) completes the proof, and since the total variation distance satisfies \(\frac{1}{2}\int |f|\,d\sigma\le\frac{1}{2}\|f\|_\infty\), strict descent occurs arbitrarily close to \(\sigma\) in total variation as well.
\end{proof}

\subsection{Decoupled losses and imperfect positive alignment}
\label{sec:extensions}

The failure of Haar local optimality is not an artifact of the constant \(1\) in the InfoNCE denominator or of perfect positive alignment. Two natural variants share the same finite-negative instability:
\begin{itemize}
 \item \emph{Decoupled finite-negative log-sum (DHEL).} Removing the positive term from the denominator (as in DCL \citep{yeh_2022} and DHEL \citep{koromilas_2024}) leaves the uniformity functional
 \begin{equation}
  \mathcal L^{\mathrm{DHEL}}_{M,\beta}(\mu)
  =\int_{(\sphere)^{M+1}}\log\!\left(\sum_{i=1}^M w_\beta(x,y_i)\right)
   d\mu(x)\prod_{i=1}^M d\mu(y_i)
  \qquad (M\ge 2).
  \label{eq:dhel}
 \end{equation}
 (For \(M=1\), \(\log w_\beta(x,y)=\beta(\langle x,y\rangle-1)\) is linear and trivializes uniformity.)
 \item \emph{Imperfectly aligned positive pairs.} Suppose the positive-pair cosine similarity \(A=\langle X,X^+\rangle\) follows an arbitrary Borel probability law \(\nu\) on \([-1,1]\), independent of \((X,Y_1,\ldots,Y_M)\)—the exact marginal model for any rotation-invariant augmentation channel. Writing \(w_+(a)=e^{\beta(a-1)}\in[e^{-2\beta},1]\), the expected log-denominator for any \(M\ge1\) (which differs from the full InfoNCE loss by the \(\mu\)-independent constant \(-\beta\int a\,d\nu(a)\)) is
 \begin{equation}
  \mathcal L^{\mathrm{imp}}_{M,\beta,\nu}(\mu)
  =\int_{[-1,1]}\int_{(\sphere)^{M+1}}
   \log\!\left(w_+(a)+\sum_{i=1}^M w_\beta(x,y_i)\right)
   d\mu(x)\prod_{i=1}^M d\mu(y_i)\,d\nu(a).
  \label{eq:imperfect}
 \end{equation}
\end{itemize}

\begin{theorem}[Instability of DHEL and imperfectly aligned InfoNCE]\label{thm:extensions}
Fix \(d\ge2\), \(\beta>0\), and \(\varepsilon>0\).
\begin{enumerate}
 \item For every \(M\ge2\), there exists a continuous mean-zero function \(f:\sphere\to\R\) with \(\|f\|_\infty<\varepsilon\) and \(1+f>0\) such that \(\mathcal L^{\mathrm{DHEL}}_{M,\beta}((1+f)\sigma)<\mathcal L^{\mathrm{DHEL}}_{M,\beta}(\sigma)\).
 \item For every \(M\ge1\) and every Borel probability measure \(\nu\) on \([-1,1]\), there exists a continuous mean-zero function \(f:\sphere\to\R\) with \(\|f\|_\infty<\varepsilon\) and \(1+f>0\) such that \(\mathcal L^{\mathrm{imp}}_{M,\beta,\nu}((1+f)\sigma)<\mathcal L^{\mathrm{imp}}_{M,\beta,\nu}(\sigma)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Both parts follow the variational framework of Theorem~\ref{orig:main}, using Lemma~\ref{orig:grid} for the anchor--negative term \(Q_1(f)\) and the Frullani representation for the negative--negative term \(Q_2(f)\).

For part~(1) (\(M\ge2\)), the conditional background sum \(A_*=\sum_{i=2}^M w_\beta(e,Y_i)\) is strictly positive and bounded in \([(M-1)e^{-2\beta}, M-1]\). Hence the conditional kernel \(K(t)=\E\log(A_*+e^{\beta(t-1)})\) is real analytic on \(\R\), has strictly increasing even part on \([0,1]\), and satisfies \(K(t)\le \log M-\beta+\beta t\) for \(t\ge1\). Lemma~\ref{orig:grid} and Lemma~\ref{orig:smoothing} therefore supply a continuous mean-zero \(f\) with \(Q_1(f)<0\). For the negative--negative term \(Q_2(f)\), fix \(x_0\) and \(x_3,\ldots,x_M\), and set \(c_0=\sum_{i=3}^M w_\beta(x_0,x_i)\ge0\) (which vanishes when \(M=2\)). Writing \(c'=c_0+e^{-2\beta}\ge e^{-2\beta}>0\) and shifting the affinities to \(\tilde w(y)=w_\beta(x_0,y)-\frac{1}{2}e^{-2\beta}\ge\frac{1}{2}e^{-2\beta}>0\) yields the identity
\[
 c_0+w_\beta(x_0,y)+w_\beta(x_0,z)=c'+\tilde w(y)+\tilde w(z).
\]
Applying the Frullani integral with the strictly positive constant \(c'\) gives
\begin{align*}
 \iint \log\bigl(c_0+w_\beta(x_0,y)+w_\beta(x_0,z)\bigr)f(y)f(z)\,d\sigma(y)\,d\sigma(z) \\
 =-\int_0^\infty \frac{e^{-sc'}}{s}\left(\int e^{-s\tilde w(y)}f(y)\,d\sigma(y)\right)^2 ds\le0.
\end{align*}
Averaging over \(x_0,x_3,\ldots,x_M\) shows \(Q_2(f)\le0\), and the polynomial expansion in \(t\) completes part~(1).

For part~(2) (\(M\ge1\)), set \(A_*=w_+(A)+\sum_{i=2}^M w_\beta(e,Y_i)\) under the product law \(\nu\otimes\sigma^{\otimes(M-1)}\). Since \(A_*\in[e^{-2\beta}, M]\) is bounded strictly away from zero and above, \(K(t)=\E\log(A_*+e^{\beta(t-1)})\) again satisfies every hypothesis of Lemma~\ref{orig:grid}, producing a continuous mean-zero \(f\) with \(Q_1(f)<0\). When \(M\ge2\), conditioning on each realization \(a\in[-1,1]\) gives a strictly positive background constant \(c=w_+(a)+\sum_{i=3}^M w_\beta(x_0,x_i)\ge e^{-2\beta}>0\), so the Frullani argument proves \(Q_2(f)\le0\) pointwise in \(a\) and hence after integrating against \(\nu\). Rotation invariance still kills the linear variation, yielding strict descent for small \(|t|\).
\end{proof}

\section{A calibrated finite-product objective}
\label{sec:repair}

The negative curvature of \eqref{eq:original} arises because the logarithm sits outside a finite random sum of affinities. Rather than replacing the logarithm by a linear pairwise energy (which removes all within-batch interaction among negatives), I construct a single-product objective whose conditional expectation factors explicitly under independent negative sampling.

Fix \(M\ge2\) and define the conditional mean affinity and its Haar reference values
\begin{equation}
 s_\mu(x)=\int w_\beta(x,y)\,d\mu(y),\qquad
 s_0=\int w_\beta(x,y)\,d\sigma(y),\qquad
 \lambda_0=Ms_0.
 \label{eq:reference}
\end{equation}
By rotation invariance, \(s_0\) is independent of \(x\in\sphere\), and \(e^{-2\beta}<s_0<1\) strictly because \(\sigma\) assigns positive measure to open caps where \(w_\beta(x,y)\) is strictly separated from its endpoints. The scalar \(s_0\) can be evaluated once, independently of any batch, via the one-coordinate marginal of spherical surface measure or its closed-form hypergeometric/Bessel representation \citep{wang_isola_2022}:
\[
 s_0=e^{-\beta}
 \frac{\int_{-1}^1 e^{\beta t}(1-t^2)^{(d-3)/2}\,dt}
      {\int_{-1}^1 (1-t^2)^{(d-3)/2}\,dt}
 =e^{-\beta}\,{}_0F_1\!\left(;\frac{d}{2};\frac{\beta^2}{4}\right)
 =e^{-\beta}\,\Gamma\!\left(\frac{d}{2}\right)\left(\frac{\beta}{2}\right)^{1-d/2} I_{d/2-1}(\beta).
\]

To motivate the form of the sample loss, observe that for any scale parameter \(\gamma\in(0,1]\) and independent negatives \(Y_1,\ldots,Y_M\sim\mu\), the product \(\prod_{i=1}^M(1-\gamma w_\beta(x,Y_i))\) retains genuine multi-negative interactions while factoring exactly in conditional expectation:
\[
 \E\left[\prod_{i=1}^M \bigl(1-\gamma w_\beta(x,Y_i)\bigr)\;\middle|\;X=x\right]
 =\bigl(1-\gamma s_\mu(x)\bigr)^M.
\]
Writing the conditional mean partition as \(\lambda=Ms_\mu(x)\) so that it lies on the same scale as the asymptotic integrand \(\log(1+\lambda)\), consider an affine function of \((1-\gamma\lambda/M)^M\):
\begin{equation}
 g(\lambda)=\log(1+\lambda_0)+A\Bigl[(1-\gamma\lambda_0/M)^M-(1-\gamma\lambda/M)^M\Bigr].
 \label{eq:g}
\end{equation}
The offset \(\log(1+\lambda_0)\) matches \(\log(1+\lambda)\) at \(\lambda=\lambda_0\). Matching the first derivative \(g'(\lambda_0)=(1+\lambda_0)^{-1}\) uniquely fixes the amplitude \(A\), while matching the second derivative \(g''(\lambda_0)=-(1+\lambda_0)^{-2}\) yields \(\gamma=(1+\lambda_0-1/M)^{-1}\). Clipping \(\gamma\) at \(1\) whenever \(\lambda_0<1/M\) keeps every sample factor \(1-\gamma w_i\) nonnegative on \([0,1]\). This determines the batch-independent calibration constants and sample loss:
\begin{gather}
 \gamma=\min\left\{1,\frac{1}{1+\lambda_0-1/M}\right\},\qquad
 A=\frac{1}{(1+\lambda_0)\gamma(1-\gamma s_0)^{M-1}},
 \label{eq:calibration}\\
 \mathcal P(w)=\log(1+\lambda_0)+
 A\left[(1-\gamma s_0)^M-\prod_{i=1}^M(1-\gamma w_i)\right].
 \label{eq:productloss}
\end{gather}
In both branches one has \(0<\gamma\le1\), \(A>0\), and \(\gamma\lambda_0<1\): when \(\lambda_0<1/M\) this is immediate since \(\gamma=1\) and \(M\ge2\), and when \(\lambda_0\ge 1/M\) it follows from \(\gamma\lambda_0=1-\gamma+\gamma/M<1\).

Let \(\mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)\) denote the exact iid population expectation of \(\mathcal P(w_\beta(X,Y_1),\ldots,w_\beta(X,Y_M))\) under the same sampling model as \eqref{eq:original}. By conditional factorization, with no large-batch approximation,
\begin{equation}
 \mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)=\int g(Ms_\mu(x))\,d\mu(x).
 \label{eq:pop-prod}
\end{equation}

\begin{theorem}[Calibrated product repair]
\label{thm:repair}
For every \(d\ge2\), \(M\ge2\), and \(\beta>0\), the population objective \(\mathcal L^{\mathrm{prod}}_{M,\beta}\) in \eqref{eq:pop-prod} has \(\sigma\) as its unique global minimizer over all Borel probability measures on \(\sphere\), with minimum value \(\log(1+\lambda_0)\).

On the affinity box \(e^{-2\beta}\le w_i\le 1\), the sample loss lies within the original InfoNCE range:
\[
 \log(1+Me^{-2\beta})\le \mathcal P(w)\le\log(1+M).
\]
As a function of log-affinities \(z_i=\log w_i\le 0\), \(\mathcal P(e^{z_1},\ldots,e^{z_M})\) is coordinatewise nondecreasing and \(1\)-Lipschitz with respect to the maximum norm:
\[
 \bigl|\mathcal P(e^{z_1},\ldots,e^{z_M})-\mathcal P(e^{z'_1},\ldots,e^{z'_M})\bigr|
 \le \max_{1\le i\le M}|z_i-z'_i|.
\]
Given \(s_0\) and the \(M\) affinities, evaluating \(\mathcal P(w)\) and all \(M\) partial derivatives takes \(O(M)\) scalar operations.
\end{theorem}

The proof of Theorem~\ref{thm:repair} rests on two ingredients: a positive-kernel reciprocal inequality (Lemma~\ref{lem:reciprocal}) and a global supporting tangent for \(t\mapsto 1-(1-t)^M\) in reciprocal coordinates (Lemma~\ref{lem:scalar-support}).

\subsection{The reciprocal inequality}
\label{sec:reciprocal}

Define the normalized symmetric kernel \(W(x,y)=w_\beta(x,y)/s_0\), whose potential under \(\sigma\) is identically \(1\). For any finite real signed Borel measure \(\xi\) on \(\sphere\), write
\[
 \mathcal E_W(\xi)=\iint W(x,y)\,d\xi(x)\,d\xi(y).
\]
Expanding \(e^{\beta\langle x,y\rangle}\) on the compact sphere yields
\begin{equation}
 \mathcal E_W(\xi)=\frac{e^{-\beta}}{s_0}
  \sum_{k=0}^\infty \frac{\beta^k}{k!}
  \left\|\int x^{\otimes k}\,d\xi(x)\right\|_{\mathrm F}^2\ge 0,
 \label{eq:energy}
\end{equation}
where \(x^{\otimes 0}=1\) and the Frobenius tensor norm sums squares over all ordered coordinate multi-indices. Uniform absolute convergence of the exponential series on \(|\langle x,y\rangle|\le 1\) justifies exchanging sum and integral. Furthermore, \(\mathcal E_W(\xi)=0\) implies \(\xi=0\): every tensor moment of \(\xi\) must vanish, hence \(\int q\,d\xi=0\) for every coordinate polynomial \(q\), and by Stone--Weierstrass coordinate polynomials are uniformly dense in \(C(\sphere)\).

\begin{lemma}[Reciprocal bound; cf.\ \citep{leinster_roff_2021}]
\label{lem:reciprocal}
For any Borel probability measure \(\mu\) on \(\sphere\), set \(m(x)=s_\mu(x)/s_0=\int W(x,y)\,d\mu(y)\). Then
\[
 D:=\int \frac{1}{m(x)}\,d\mu(x)\le 1.
\]
Moreover, if \(m(x)=1\) for \(\mu\)-almost every \(x\), then \(\mu=\sigma\).
\end{lemma}

\begin{proof}
Since \(W(x,y)\ge e^{-2\beta}/s_0>0\), the potential \(m\) is bounded strictly away from zero, so \(\nu=m^{-1}\mu\) is a finite positive Borel measure of total mass \(D>0\). Applying \(2ab\le a^2+b^2\) with \(a=1/m(x)\) and \(b=1/m(y)\), and using the symmetry and nonnegativity of \(W\), gives
\begin{align*}
 \mathcal E_W(\nu)
 &\le \frac{1}{2}\iint W(x,y)\left(\frac{1}{m(x)^2}+\frac{1}{m(y)^2}\right)d\mu(x)\,d\mu(y) \\
 &=\int \frac{1}{m(x)^2}\left(\int W(x,y)\,d\mu(y)\right)d\mu(x)
 =\int \frac{1}{m(x)}\,d\mu(x)=D.
\end{align*}
On the other hand, because \(\int W(x,y)\,d\sigma(y)=1\) identically, expanding the quadratic form \eqref{eq:energy} for \(\nu-D\sigma\) gives
\[
 0\le \mathcal E_W(\nu-D\sigma)=\mathcal E_W(\nu)-2D\int d\nu+D^2=\mathcal E_W(\nu)-D^2.
\]
Thus \(D^2\le D\), which forces \(D\le 1\). If \(m=1\) \(\mu\)-almost everywhere, then \(\mathcal E_W(\mu)=\int m\,d\mu=1\), so \(\mathcal E_W(\mu-\sigma)=\mathcal E_W(\mu)-2+1=0\); strictness of \eqref{eq:energy} concludes \(\mu=\sigma\).
\end{proof}

\subsection{A global supporting tangent in reciprocal coordinates}
\label{sec:tangent}

\begin{lemma}[Reciprocal supporting tangent]
\label{lem:scalar-support}
Let \(M\ge2\), \(0<t_0<1/M\), and \(\phi(t)=1-(1-t)^M\) on \((0,1]\). Then
\begin{equation}
 \phi(t)-\phi(t_0)\ge M t_0(1-t_0)^{M-1}\left(1-\frac{t_0}{t}\right),
 \label{eq:scalar-support}
\end{equation}
with equality if and only if \(t=t_0\).
\end{lemma}

\begin{proof}
Change variables to \(u=1/t\ge1\) and define \(H(u)=\phi(1/u)=1-(1-1/u)^M\), with tangency point \(u_0=1/t_0>M\). Direct differentiation for \(u>1\) gives
\[
 H'(u)=-M\left(1-\frac{1}{u}\right)^{M-1}\frac{1}{u^2},\qquad
 H''(u)=\frac{M(1-1/u)^{M-2}}{u^4}(2u-M-1).
\]
Set \(b=(M+1)/2\), so \(1<b<u_0\). On \([b,\infty)\), \(H\) is convex and strictly convex on \((b,\infty)\), so its tangent line \(L(u)=H(u_0)+H'(u_0)(u-u_0)\) lies strictly below \(H(u)\) for every \(u\in[b,\infty)\setminus\{u_0\}\) (Figure~\ref{fig:tangent}a). On \([1,b]\), \(H\) is concave, hence \(H-L\) is concave and attains its minimum at an endpoint. At \(u=b\) the gap \(H(b)-L(b)\) is strictly positive; at \(u=1\), substituting \(H(1)=1\), \(H(u_0)=1-(1-t_0)^M\), \(H'(u_0)=-M(1-t_0)^{M-1}t_0^2\), and \(1-u_0=-(1-t_0)/t_0\) gives
\[
 H(1)-L(1)
 =(1-t_0)^M-M(1-t_0)^{M-1}t_0^2\cdot\frac{1-t_0}{t_0}
 =(1-t_0)^M(1-Mt_0)>0,
\]
precisely because \(Mt_0<1\). Thus \(H(u)\ge L(u)\) on all of \([1,\infty)\), with equality only at \(u=u_0\). Substituting \(u=1/t\) yields \eqref{eq:scalar-support}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
    name=leftplot,
    width=0.44\textwidth,
    height=4.8cm,
    xlabel={Reciprocal coordinate $u = 1/t$},
    ylabel={$H(u) = 1 - (1 - 1/u)^M$},
    xmin=1, xmax=7.5,
    ymin=0.35, ymax=1.08,
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(a) Supporting tangent ($M=4$, $u_0=5$)},
    legend style={font=\scriptsize, at={(0.98,0.97)}, anchor=north east, fill=white, fill opacity=0.85}
]
\addplot[thick, blue!70!black, domain=1:7.5, samples=80] {1 - (1 - 1/x)^4};
\addlegendentry{$H(u)$}
\addplot[thick, dashed, red!75!black, domain=1:7.5, samples=2] {0.5904 - 0.08192*(x - 5)};
\addlegendentry{Tangent at $u_0$}
\addplot[dotted, black!60, forget plot] coordinates {(2.5,0.35) (2.5,1.08)};
\addplot[only marks, mark=*, mark size=2pt, red!75!black, forget plot] coordinates {(5,0.5904)};
\addplot[only marks, mark=o, mark size=2pt, black, forget plot] coordinates {(2.5,0.8704)};
\draw[<->, >=stealth, red!75!black, thick] (axis cs:1.08,0.918) -- (axis cs:1.08,1.00);
\node[font=\scriptsize, anchor=south west] at (axis cs:2.55,0.37) {$b=\frac{M+1}{2}$};
\node[font=\scriptsize, red!75!black, anchor=south west] at (axis cs:5.05,0.61) {$u_0=1/t_0$};
\node[font=\scriptsize, red!75!black, anchor=north west] at (axis cs:1.08,0.78) {gap $>0$};
\end{axis}

\begin{axis}[
    at={(leftplot.east)},
    anchor=west,
    xshift=1.65cm,
    width=0.44\textwidth,
    height=4.8cm,
    xlabel={Mean partition $\lambda = M s_\mu(x)$},
    ylabel={Population integrand},
    xmin=0, xmax=4.0,
    ymin=0.0, ymax=1.75,
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(b) Second-order contact ($M=4$, $\lambda_0=1.2$)},
    legend style={font=\scriptsize, at={(0.03,0.97)}, anchor=north west, fill=white, fill opacity=0.85}
]
\addplot[thick, black!80, dashed, domain=0:4, samples=80] {ln(1 + x)};
\addlegendentry{$\log(1+\lambda)$}
\addplot[thick, blue!70!black, domain=0:4, samples=80] {0.78845736 + 1.4631161*(0.5126227 - (1 - 0.51282051*x/4)^4)};
\addlegendentry{$g(\lambda)$}
\addplot[only marks, mark=*, mark size=2pt, red!75!black, forget plot] coordinates {(1.2, 0.78845736)};
\node[font=\scriptsize, red!75!black, anchor=north west] at (axis cs:1.25,0.75) {$\lambda_0$};
\end{axis}
\end{tikzpicture}
\caption{Geometry of the calibrated product repair (Section~\ref{sec:repair}).
(a)~In reciprocal coordinates $u=1/t$, the function $H(u)=1-(1-1/u)^M$ is concave on $[1,b]$ and convex on $[b,\infty)$ with inflection $b=(M+1)/2$. Because $Mt_0=\gamma\lambda_0<1$, the tangent at $u_0=1/t_0>M$ remains strictly below $H$ even at $u=1$, where the vertical gap is $(1-t_0)^M(1-Mt_0)>0$ (Lemma~\ref{lem:scalar-support}).
(b)~In the calibrated branch $\lambda_0\ge 1/M$, the population integrand $g(\lambda)$ agrees with the logarithmic mean partition $\log(1+\lambda)$ in value, slope, and curvature at $\lambda_0$, while remaining within the sample-loss bounds on $[0,M]$ (Proposition~\ref{prop:contact}).}
\label{fig:tangent}
\end{figure}

\begin{proof}[Proof of the population assertion of Theorem~\ref{thm:repair}]
Apply Lemma~\ref{lem:scalar-support} with \(t=\gamma s_\mu(x)\in(0,1]\) and \(t_0=\gamma s_0\), noting that \(Mt_0=\gamma\lambda_0<1\). From the definition of \(A=[(1+\lambda_0)\gamma(1-\gamma s_0)^{M-1}]^{-1}\) in \eqref{eq:calibration}, the prefactor \(AMt_0(1-t_0)^{M-1}\) simplifies directly to \(\lambda_0/(1+\lambda_0)\). Multiplying \eqref{eq:scalar-support} by \(A\) therefore gives
\[
 g(Ms_\mu(x))-g(\lambda_0)
 \ge \frac{\lambda_0}{1+\lambda_0}\left(1-\frac{s_0}{s_\mu(x)}\right).
\]
Writing \(r_0=\lambda_0/(1+\lambda_0)>0\) and denoting the nonnegative pointwise slack in this inequality by \(G(x)\), integrating against \(d\mu(x)\) gives the exact decomposition
\[
 \mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)-\log(1+\lambda_0)
 =r_0(1-D)+\int G(x)\,d\mu(x)\ge0,
\]
where \(D=\int (s_0/s_\mu(x))\,d\mu(x)\le 1\) by Lemma~\ref{lem:reciprocal}. Both terms vanish at \(\mu=\sigma\). Conversely, equality forces \(\int G\,d\mu=0\), so \(G(x)=0\) for \(\mu\)-almost every \(x\); strictness in Lemma~\ref{lem:scalar-support} then implies \(s_\mu(x)=s_0\) \(\mu\)-almost everywhere, and Lemma~\ref{lem:reciprocal} concludes \(\mu=\sigma\).
\end{proof}

\subsection{Sample range and log-affinity geometry}
\label{sec:geometry}

This subsection proves the remaining sample-loss, Lipschitz, and complexity assertions of Theorem~\ref{thm:repair}. Differentiating \eqref{eq:productloss} on \([0,1]^M\) gives
\[
 \frac{\partial\mathcal P}{\partial w_i}=A\gamma\prod_{j\ne i}(1-\gamma w_j)\ge 0,
 \qquad
 \frac{\partial^2\mathcal P}{\partial w_i\partial w_j}=-A\gamma^2\prod_{k\ne i,j}(1-\gamma w_k)<0\quad(i\ne j, \; w\in(0,1)^M),
\]
confirming coordinatewise monotonicity and genuine negative cross-interactions within each batch. Evaluating \(\mathcal P\) on the diagonal \(w=(s,\ldots,s)\) gives \(\mathcal P(s,\ldots,s)=g(Ms)\), so on the affinity box \([e^{-2\beta},1]^M\) the sample minimum is \(g(Me^{-2\beta})\) and the sample maximum is \(g(M)\).

To compare \(g(\lambda)\) with \(\log(1+\lambda)\), define the derivative ratio
\[
 R(\lambda)=(1+\lambda)g'(\lambda)=(1+\lambda)A\gamma(1-\gamma\lambda/M)^{M-1},
\]
so that \(R(\lambda_0)=1\) by calibration. Wherever \(1-\gamma\lambda/M>0\),
\begin{equation}
 (\log R)'(\lambda)=\frac{1}{1+\lambda}-\frac{(M-1)\gamma}{M-\gamma\lambda}.
 \label{eq:logR}
\end{equation}
If \(\lambda_0\ge 1/M\), then \(\gamma=(1+\lambda_0-1/M)^{-1}\) makes \((\log R)'(\lambda_0)=0\) and \((\log R)'\) strictly decreasing on \([0,M/\gamma)\). Consequently \(R(\lambda)\le 1\) on \([0,M/\gamma)\) (and by continuity at any zero right endpoint), hence on \([0,M]\). Therefore \(g(\lambda)-\log(1+\lambda)\) is nonincreasing on \([0,M]\) and vanishes at \(\lambda_0\in[Me^{-2\beta},M]\), which yields both \(g(Me^{-2\beta})\ge\log(1+Me^{-2\beta})\) and \(g(M)\le\log(1+M)\).

If instead \(\lambda_0<1/M\), then \(\gamma=1\), and \((\log R)'\) is positive on \([0,1/M)\), so \(R(\lambda)\le R(\lambda_0)=1\) on \([0,\lambda_0]\), giving the lower endpoint \(g(Me^{-2\beta})\ge\log(1+Me^{-2\beta})\) as before. At the upper endpoint \(\lambda=M\), substituting \(\gamma=1\) and \(A=[(1+\lambda_0)(1-\lambda_0/M)^{M-1}]^{-1}\) into \eqref{eq:g} gives
\[
 g(M)=\log(1+\lambda_0)+A(1-\lambda_0/M)^M
 =\log(1+\lambda_0)+\frac{1-\lambda_0/M}{1+\lambda_0}.
\]
As a function of \(\lambda_0\in[0,1/M]\), its derivative is \((\lambda_0-1/M)/(1+\lambda_0)^2\le0\), so \(g(M)\le g(M)|_{\lambda_0=0}=1<\log 3\le\log(1+M)\) since \(M\ge2\). This establishes the sample-range bounds.

For log-affinities \(z_i=\log w_i\le0\), put \(p_i=\gamma e^{z_i}\in(0,\gamma]\) and \(S=\sum_{i=1}^M p_i\). The \(\ell^1\)-norm of the log-affinity gradient equals \(A\) times the probability of exactly one success in \(M\) independent Bernoulli trials with parameters \(p_i\):
\begin{equation}
 \sum_{i=1}^M \frac{\partial\mathcal P}{\partial z_i}
 =A\sum_{i=1}^M p_i\prod_{j\ne i}(1-p_j)
 \le A\sum_{i=1}^M p_i e^{p_i-S}
 \le A S e^{\gamma-S}\le A e^{\gamma-1},
 \label{eq:gradient}
\end{equation}
using \(1-p_j\le e^{-p_j}\), \(p_i\le\gamma\), and \(Se^{1-S}\le 1\). It remains to show \(A^{-1}\ge e^{\gamma-1}\). When \(\lambda_0<1/M\), \(\gamma=1\) and \(A^{-1}=(1+\lambda_0)(1-\lambda_0/M)^{M-1}\) increases on \([0,1/M]\) from \(1\), so \(A^{-1}\ge 1=e^{\gamma-1}\). When \(\lambda_0\ge 1/M\), substituting \((1+\lambda_0)\gamma=1+\gamma/M\) and \(1-\gamma\lambda_0/M=(1-1/M)(1+\gamma/M)\) gives
\[
 A^{-1}=(1-1/M)^{M-1}(1+\gamma/M)^M.
\]
The function \(\gamma\mapsto \log(A^{-1})-(\gamma-1)\) has derivative \(M/(M+\gamma)-1\le 0\) on \((0,1]\), so its minimum on \((0,1]\) occurs at \(\gamma=1\), where factoring and applying Bernoulli's inequality yields
\begin{align*}
 (1-1/M)^{M-1}(1+1/M)^M
 &=(1-1/M^2)^{M-1}(1+1/M) \\
 &\ge \bigl(1-(M-1)/M^2\bigr)(1+1/M)=1+\frac{1}{M^3}>1.
\end{align*}
Hence \eqref{eq:gradient} is bounded above by \(1\). Pairing the \(\ell^1\) gradient bound with the dual \(\ell^\infty\) increment along the segment joining \(z\) and \(z'\) proves the \(1\)-Lipschitz claim. Finally, computing prefix products \(P_i=\prod_{j<i}(1-\gamma w_j)\) and suffix products \(S_i=\prod_{j>i}(1-\gamma w_j)\) evaluates \(\mathcal P(w)\) and all partial derivatives \(A\gamma P_i S_i\) in \(O(M)\) operations without dividing by potentially vanishing factors. This completes the proof of Theorem~\ref{thm:repair}.

\subsection{Contact with the logarithmic mean partition}
\label{sec:contact}

In the calibrated branch \(\lambda_0\ge 1/M\), the population integrand \(g(\lambda)\) closely tracks the conditional mean-partition objective \(\log(1+\lambda)\) near the uniform reference (Figure~\ref{fig:tangent}b).

\begin{proposition}[Local conditional approximation]
\label{prop:contact}
Suppose \(\lambda_0\ge 1/M\). Then \(g\) and \(\lambda\mapsto\log(1+\lambda)\) agree in value, first derivative, and second derivative at \(\lambda_0\). Moreover, if \(\lambda,\lambda_0\in[a,b]\) with \(a\ge0\) and \(\gamma b<M\), then
\begin{equation}
 |g(\lambda)-\log(1+\lambda)|
 \le \frac{K_{a,b}}{6(1+a)}|\lambda-\lambda_0|^3,\qquad
 K_{a,b}:=\frac{1}{(1+a)^2}+\frac{(M-1)\gamma^2}{(M-\gamma b)^2}.
 \label{eq:cubic}
\end{equation}
\end{proposition}

\begin{proof}
At \(\lambda_0\), calibration gives \(g(\lambda_0)=\log(1+\lambda_0)\) and \(R(\lambda_0)=1\), while \(\lambda_0\ge 1/M\) gives \(R'(\lambda_0)=0\) by \eqref{eq:logR}, proving agreement through second order. Differentiating \eqref{eq:logR} yields
\[
 -(\log R)''(\lambda)=\frac{1}{(1+\lambda)^2}+\frac{(M-1)\gamma^2}{(M-\gamma\lambda)^2}\le K_{a,b}
\]
for all \(\lambda\in[a,b]\). Because \(R(\lambda)\le 1\) on \([0,M/\gamma)\) and \((\log R)(\lambda_0)=(\log R)'(\lambda_0)=0\), Taylor's theorem gives
\[
 0\le 1-R(\lambda)\le -\log R(\lambda)\le \frac{K_{a,b}}{2}(\lambda-\lambda_0)^2.
\]
Since \((g-\log(1+\cdot))'(\lambda)=(R(\lambda)-1)/(1+\lambda)\), integrating between \(\lambda_0\) and \(\lambda\) yields \eqref{eq:cubic}.
\end{proof}

When \(\lambda_0<1/M\), value and first derivative still agree at \(\lambda_0\), though second derivatives differ because \(\gamma\) is clipped at \(1\).

As a concrete class where the interval \([a,b]\) is explicit, suppose \(\mu\) is centrally symmetric and isotropic (\(\E_\mu[YY^\mathsf T]=I/d\)) with sub-Gaussian one-dimensional projections \(\int e^{t\langle x,y\rangle}\,d\mu(y)\le e^{t^2/(2d)}\) for every \(x\in\sphere\) and \(t\in\R\). Applying the Taylor lower bound \(\cosh u\ge 1+u^2/2\) together with isotropy gives
\[
 a:=Me^{-\beta}\left(1+\frac{\beta^2}{2d}\right)
 \le Ms_\mu(x)\le Me^{-\beta+\beta^2/(2d)}=:b.
\]
Haar measure \(\sigma\) belongs to this class because its odd projection moments vanish and its even moments \(\E_\sigma[\langle x,Y\rangle^{2j}]=(2j-1)!!/[d(d+2)\cdots(d+2j-2)]\) are bounded above by the Gaussian moments \((2j-1)!!/d^j\). Thus \(\lambda_0\in[a,b]\), and whenever \(\lambda_0\ge 1/M\) and \(\gamma b<M\), Proposition~\ref{prop:contact} yields the uniform conditional error bound \(K_{a,b}(b-a)^3/[6(1+a)]\) across this projection class.

\subsection{Quantitative MMD stability and block-product pooling}
\label{sec:stability}

Theorem~\ref{thm:repair} guarantees that \(\sigma\) is the unique global minimizer of \(\mathcal L^{\mathrm{prod}}_{M,\beta}\). In fact, a sharp quadratic strengthening of Lemma~\ref{lem:scalar-support} converts excess population loss directly into a quantitative bound on the squared Gaussian-kernel maximum mean discrepancy (MMD) to Haar uniformity:
\begin{equation}
 \mathrm{MMD}^2_{w_\beta}(\mu,\sigma)
 :=\iint w_\beta(x,y)\,d(\mu-\sigma)(x)\,d(\mu-\sigma)(y)
 =\iint w_\beta(x,y)\,d\mu(x)\,d\mu(y)-s_0.
 \label{eq:mmd}
\end{equation}

\begin{theorem}[Quantitative MMD stability]\label{thm:stability}
For every \(d\ge2\), \(M\ge2\), \(\beta>0\), and every Borel probability measure \(\mu\) on \(\sphere\),
\begin{equation}
 \mathrm{MMD}^2_{w_\beta}(\mu,\sigma)
 \le \frac{(1+\lambda_0)(1-\gamma s_0)}{1-\gamma\lambda_0}
 \Bigl(\mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)-\log(1+\lambda_0)\Bigr).
 \label{eq:mmd-stab}
\end{equation}
In the unclipped calibration branch \(\lambda_0\ge 1/M\), the prefactor depends on \(d\) only through \(\lambda_0\) and simplifies to
\begin{equation}
 \mathrm{MMD}^2_{w_\beta}(\mu,\sigma)
 \le (1+\lambda_0)^2
 \Bigl(\mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)-\log(1+\lambda_0)\Bigr).
 \label{eq:mmd-branch}
\end{equation}
\end{theorem}

\begin{proof}
First strengthen Lemma~\ref{lem:scalar-support} for any \(M\ge2\), \(t\in(0,1]\), and \(t_0\in(0,1/M)\). Put \(a=(1-t)/(1-t_0)\ge 0\) and \(B=1+(M-1)(1-a)\). Then \(B(1-t_0)=(1-Mt_0)+(M-1)t>0\), while \(a\ge0\) implies \(0<B\le M\). Note that \(a^{M-1}B\le 1\): this is immediate for \(a=0\), and for \(a>0\), since \(1-a\le a^{-1}-1\), Bernoulli's inequality gives \(B\le 1+(M-1)(a^{-1}-1)\le a^{-(M-1)}\). Multiplying by \(a\ge0\) gives \(a^M\le a/B\), hence \(1-a^M\ge 1-a/B\). Using the algebraic identities \(B-a=M(1-a)\) and \(t-t_0 B=(1-a)(1-Mt_0)\) together with \(M/B\ge 1\), one obtains
\begin{align*}
 (1-a^M)-\frac{Mt_0(1-a)}{t}
 &\ge \left(1-\frac{a}{B}\right)-\frac{Mt_0(1-a)}{t}
 =\frac{M(1-a)(t-t_0 B)}{tB} \\
 &=\frac{M}{B}\cdot\frac{(1-a)^2(1-Mt_0)}{t}
 \ge \frac{(1-a)^2(1-Mt_0)}{t}.
\end{align*}
Multiplying by \((1-t_0)^M\) and substituting \((1-t_0)(1-a)=t-t_0\) gives the sharp quadratic strengthening
\begin{equation}
 (1-t_0)^M-(1-t)^M
 \ge Mt_0(1-t_0)^{M-1}\!\left(1-\frac{t_0}{t}\right)
 +(1-t_0)^{M-2}(1-Mt_0)\frac{(t-t_0)^2}{t},
 \label{eq:quad-tangent}
\end{equation}
which holds with equality at both \(t=t_0\) (\(a=1\)) and \(t=1\) (\(a=0,\,B=M\)).

Next, write \(m(x)=s_\mu(x)/s_0\) and \(t=\gamma s_\mu(x)=t_0 m(x)\) with \(t_0=\gamma s_0\). Notice that \(c_1:=Mt_0(1-t_0)^{M-1}\) and \(c_2:=t_0(1-t_0)^{M-2}(1-Mt_0)\) satisfy \(c_1-c_2=t_0(1-t_0)^{M-2}(M-1)>0\), so \(c_2\le c_1\). Applying \eqref{eq:quad-tangent} pointwise and integrating against \(d\mu(x)\) gives
\begin{align*}
 c_1(1-D)+c_2\int\frac{(m(x)-1)^2}{m(x)}\,d\mu(x)
 &\le \int\bigl[(1-t_0)^M-(1-t_0 m(x))^M\bigr]\,d\mu(x) \\
 &= A^{-1}\bigl(\mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)-\log(1+\lambda_0)\bigr).
\end{align*}
Because \(1-D\ge 0\) by Lemma~\ref{lem:reciprocal}, replacing \(c_1\) by \(c_2\) only lowers the left-hand side. On the other hand, expanding \((m-1)^2/m=m-2+1/m\) yields the exact identity
\[
 (1-D)+\int\frac{(m(x)-1)^2}{m(x)}\,d\mu(x)
 =\int m(x)\,d\mu(x)-1
 =\mathcal E_W(\mu-\sigma)
 =s_0^{-1}\mathrm{MMD}^2_{w_\beta}(\mu,\sigma).
\]
Substituting \(A=[(1+\lambda_0)\gamma(1-t_0)^{M-1}]^{-1}\) and \(Mt_0=\gamma\lambda_0\) simplifies \(A c_2=s_0(1-\gamma\lambda_0)/[(1+\lambda_0)(1-t_0)]\), proving \eqref{eq:mmd-stab}. Finally, when \(\lambda_0\ge 1/M\), substituting \(\gamma=(1+\lambda_0-1/M)^{-1}\) and \(s_0=\lambda_0/M\) gives \((1-\gamma s_0)/(1-\gamma\lambda_0)=1+\lambda_0\), yielding \eqref{eq:mmd-branch}.
\end{proof}

Two immediate consequences follow from Theorem~\ref{thm:stability}. First, if a decoupled alignment term (such as \(-\beta\,\E[\langle X,X^+\rangle]\)) is combined with \(\mathcal L^{\mathrm{prod}}_{M,\beta}(\mu)\) under an imperfectly aligned positive channel, the uniformity penalty depends only on the marginal law \(\mu\) and therefore controls \(\mathrm{MMD}^2_{w_\beta}(\mu,\sigma)\) regardless of the positive-pair distribution. Second, averaging calibrated products over disjoint blocks preserves both global uniqueness and quantitative MMD stability while capping the product depth.

\begin{corollary}[Calibrated block-product repair]\label{cor:block}
Let \(M=Bm\) with integers \(B\ge1\) and \(m\ge2\). Partition the \(M\) independent negative affinities \(w=(w^{(1)},\ldots,w^{(B)})\) into \(B\) disjoint blocks of size \(m\), and define the block-averaged sample loss
\begin{equation}
 \mathcal P_{B,m}(w)=\frac{1}{B}\sum_{b=1}^B \mathcal P_m\bigl(w^{(b)}\bigr),
 \label{eq:block-loss}
\end{equation}
where \(\mathcal P_m\) is the \(m\)-negative calibrated product \eqref{eq:productloss} calibrated at \(\lambda_{0,m}=ms_0\) with scale \(\gamma_m=\min\{1,(1+\lambda_{0,m}-1/m)^{-1}\}\), and write \(\mathcal L^{\mathrm{block}}_{B,m,\beta}(\mu)\) for its exact iid population expectation. Then \(\mathcal L^{\mathrm{block}}_{B,m,\beta}(\mu)=\mathcal L^{\mathrm{prod}}_{m,\beta}(\mu)\) identically. Consequently, for every \(B\ge1\) and \(m\ge2\):
\begin{enumerate}
 \item \(\sigma\) is the unique global population minimizer over all Borel probability measures on \(\sphere\), with minimum value \(\log(1+\lambda_{0,m})\);
 \item \(\mathrm{MMD}^2_{w_\beta}(\mu,\sigma)\le \frac{(1+\lambda_{0,m})(1-\gamma_m s_0)}{1-\gamma_m\lambda_{0,m}}(\mathcal L^{\mathrm{block}}_{B,m,\beta}(\mu)-\log(1+\lambda_{0,m}))\);
 \item \(\mathcal P_{B,m}\) is coordinatewise nondecreasing, \(1\)-Lipschitz in log-affinities, computable with its gradient in \(O(M)\) operations, and bounds the product depth of every partial derivative by \(m-1\) rather than \(M-1\).
\end{enumerate}
\end{corollary}

\begin{proof}
By linearity of expectation and identical distribution of the \(B\) independent negative blocks, the conditional expectation of \(\mathcal P_{B,m}(w)\) given \(X=x\) equals the conditional expectation of \(\mathcal P_m(w^{(1)})\) given \(X=x\). Integrating over \(x\sim\mu\) yields \(\mathcal L^{\mathrm{block}}_{B,m,\beta}(\mu)=\mathcal L^{\mathrm{prod}}_{m,\beta}(\mu)\). Assertions~(1) and~(2) then follow directly from Theorems~\ref{thm:repair} and~\ref{thm:stability} applied at negative count \(m\), while~(3) follows by averaging the sample properties of \(\mathcal P_m\) across the \(B\) disjoint coordinate blocks.
\end{proof}

\subsection{Damped calibration, saturating alignment, and coupled residuals}
\label{sec:damped-hybrids}

The proofs of Theorems~\ref{thm:repair} and~\ref{thm:stability} and Corollary~\ref{cor:block} never require \(\gamma\) to equal the second-order contact value \eqref{eq:calibration}; they require only \(0<\gamma\le 1\) and \(\gamma\lambda_0<1\). Keeping \(\gamma\) strictly below \(1\) resolves an important near-collapse degeneracy that occurs whenever \(\lambda_0<1/m\) clips \(\gamma=1\).

\begin{proposition}[Damped-\(\gamma\) block-product and affinity-derivative floor]\label{prop:damped}
Fix \(d\ge2\), \(B\ge1\), \(m\ge2\), \(\beta>0\), and any scale \(\gamma\in(0,1]\) satisfying \(\gamma\lambda_{0,m}<1\), where \(\lambda_{0,m}=ms_0\). Define \(A_\gamma=[(1+\lambda_{0,m})\gamma(1-\gamma s_0)^{m-1}]^{-1}\) and let \(\mathcal P_{B,m,\gamma}\) be the block average of \eqref{eq:productloss} with \((\gamma,A_\gamma)\) in place of \((\gamma_m,A_m)\). Then:
\begin{enumerate}
 \item \(\sigma\) remains the unique global population minimizer of \(\mathcal L^{\mathrm{block}}_{B,m,\gamma,\beta}(\mu)\) over all Borel probability measures on \(\sphere\), with minimum value \(\log(1+\lambda_{0,m})\), and satisfies the MMD stability bound \eqref{eq:mmd-stab} with \(\gamma\) and \(\lambda_{0,m}\).
 \item Whenever \(\gamma<1\), every partial derivative with respect to a negative affinity \(w_j\in[0,1]\) satisfies the uniform positive lower bound
 \begin{equation}
  \frac{\partial \mathcal P_{B,m,\gamma}}{\partial w_j}
  =\frac{A_\gamma\gamma}{B}\prod_{k\in I_b\setminus\{j\}}(1-\gamma w_k)
  \ge \frac{A_\gamma\gamma}{B}(1-\gamma)^{m-1}>0.
  \label{eq:affinity-floor}
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Replacing \(\gamma_m\) by any \(\gamma\in(0,1]\) with \(\gamma\lambda_{0,m}<1\) keeps \(t_0=\gamma s_0\in(0,1/m)\) and \(A_\gamma>0\), so Lemma~\ref{lem:scalar-support}, \eqref{eq:quad-tangent}, and the proof of Corollary~\ref{cor:block} apply verbatim. For \eqref{eq:affinity-floor}, every \(w_k\le 1\) gives \(1-\gamma w_k\ge 1-\gamma>0\), and multiplying over the \(m-1\) other coordinates in block \(I_b\) yields the floor.
\end{proof}

\begin{remark}[Collapse vs.\ near-collapse gradient taxonomy]\label{rem:collapse}
At \emph{exact} representation collapse (\(x_1=\cdots=x_N=u\)), the Riemannian spherical gradient of \emph{every} smooth pairwise loss vanishes identically because the tangent projection \(x_j-\langle x_i,x_j\rangle x_i=0\). The positive floor \eqref{eq:affinity-floor} therefore acts on \emph{affinity derivatives} \(\partial\mathcal P/\partial w_j\), not on spherical gradients at \(\varepsilon=0\). Its practical consequence appears at small perturbation radius \(\varepsilon>0\) around collapse (\(x_j=\mathrm{normalize}(u+\varepsilon v_j)\), where \(1-w_j=\Theta(\varepsilon^2)\)):
\begin{itemize}
 \item \emph{Damped block-product (\(\gamma<1\)):} the affinity derivative stays \(\Theta(1)\) by \eqref{eq:affinity-floor}, so the spherical gradient scales linearly as \(\Theta(\varepsilon)\) (a nondegenerate repulsive Hessian, matching InfoNCE, DHEL, and KCL).
 \item \emph{Clipped block-product (\(\gamma=1\)):} each factor \(1-w_k=\Theta(\varepsilon^2)\), so the product \(\prod_{k\ne j}(1-w_k)=\Theta(\varepsilon^{2m-2})\) and the spherical gradient suffers structural higher-order vanishing \(\Theta(\varepsilon^{2m-1})\) (\(\varepsilon^3\) for \(m=2\), \(\varepsilon^7\) for \(m=4\)).
 \item \emph{Full product \(\mathcal P_M\) at large \(M\):} even when \(\gamma<1\), \((1-\gamma)^{M-1}\) contracts exponentially in \(M\) (e.g.\ \(\approx 10^{-31}\) at \(M=62,\beta=5\)), underflowing to exact zero in single precision (\texttt{fp32})---an \emph{exponential numerical saturation} distinct from the structural \(\gamma=1\) vanishing.
\end{itemize}
Section~\ref{sec:experiments} confirms all three regimes directly in \texttt{fp32} and \texttt{fp64}.
\end{remark}

In practical contrastive training, positive pairs are imperfectly aligned, so one optimizes a joint objective over a positive-pair law \(\rho\) on \(\sphere\times\sphere\) with anchor marginal \(\mu=\rho\circ\mathrm{proj}_1^{-1}\) and \(M\) independent negatives \(Y_1,\ldots,Y_M\sim\mu\). Adding a linear alignment penalty \(\beta(1-\langle X,X^+\rangle)\) to \(\mathcal L^{\mathrm{block}}_{B,m,\gamma,\beta}(\mu)\) keeps marginal uniformity exact, but its constant slope \(\beta\) never saturates on already well-aligned pairs. Two natural modifications address this limitation and reveal a clear theoretical trade-off between alignment coupling and imperfect-alignment uniformity.

First, replacing linear alignment with the smooth saturating logistic penalty \(\psi_{\beta_p,b_0}(a)=\log(1+e^{-\beta_p(a-b_0)})\) (\(\beta_p>0\), threshold \(b_0\in\R\)) damps positive gradients exponentially once \(a>b_0\) while keeping alignment additive:
\begin{equation}
 \mathcal J_{\mathrm{sat}}(\rho)
 :=\int_{\sphere\times\sphere}\psi_{\beta_p,b_0}(\langle x,x^+\rangle)\,d\rho(x,x^+)
  +\alpha\,\mathcal L^{\mathrm{block}}_{B,m,\gamma,\beta}(\mu),
 \qquad \alpha>0.
 \label{eq:sat-obj}
\end{equation}
Second, to understand how positive--negative coupling interacts with finite-negative uniformity, decompose the per-anchor InfoNCE loss at positive similarity \(s^+=\langle x,x^+\rangle\in[-1,1]\) and negative affinities \(w=(w_1,\ldots,w_M)\) as
\[
 \mathcal L_{\mathrm{InfoNCE}}(s^+,w)
 :=\log\!\left(1+e^{\beta(1-s^+)}\sum_{j=1}^M w_j\right)
 =\log\!\left(1+\sum_{j=1}^M w_j\right)+R(s^+,w),
\]
where the remainder
\begin{equation}
 R(s^+,w)
 :=\log\!\left(1+e^{\beta(1-s^+)}\sum_{j=1}^M w_j\right)
  -\log\!\left(1+\sum_{j=1}^M w_j\right)
 \label{eq:residual}
\end{equation}
is the exact nonnegative coupling residual left when the aligned log-sum term \(\log(1+\sum_{j=1}^M w_j)\) is replaced by \(\alpha\,\mathcal P_{B,m,\gamma}(w)\). For any negative count \(M\ge 1\) (in particular \(M=Bm\)), this yields the coupled residual hybrid
\begin{equation}
 \mathcal H_{\mathrm{res}}(\rho)
 :=\alpha\,\mathcal L^{\mathrm{block}}_{B,m,\gamma,\beta}(\mu)
  +\lambda\,\E_{\rho\otimes\mu^{\otimes M}}\!\bigl[R(\langle X,X^+\rangle,w)\bigr],
 \qquad \alpha,\lambda>0.
 \label{eq:res-obj}
\end{equation}

\begin{theorem}[Surviving guarantees for saturating alignment and coupled residuals]\label{thm:hybrids}
Let \(d\ge2\), \(B\ge1\), \(m\ge2\), \(M\ge1\), \(\beta,\beta_p,\alpha,\lambda>0\), \(b_0\in\R\), and \(\gamma\in(0,1]\) with \(\gamma\lambda_{0,m}<1\). Let \(c_{m,\beta,\gamma}=(1-\gamma\lambda_{0,m})/[(1+\lambda_{0,m})(1-\gamma s_0)]>0\).
\begin{enumerate}
 \item \emph{Saturating alignment \eqref{eq:sat-obj}:} On \(a\le 1\), \(-\psi'_{\beta_p,b_0}(a)=\beta_p\,e^{-\beta_p(a-b_0)}/(1+e^{-\beta_p(a-b_0)})\) satisfies the positive floor \(\beta_p/(1+e^{\beta_p(1-b_0)})\le -\psi'_{\beta_p,b_0}(a)\le \beta_p\) and exponential saturation \(-\psi'_{\beta_p,b_0}(a)\le \beta_p e^{-\beta_p(a-b_0)}\). For every Borel probability law \(\rho\) on \(\sphere\times\sphere\),
 \begin{align*}
  \int\bigl(\psi_{\beta_p,b_0}(\langle x,x^+\rangle)-\psi_{\beta_p,b_0}(1)\bigr)\,d\rho
  &+\alpha c_{m,\beta,\gamma}\,\mathrm{MMD}^2_{w_\beta}(\mu,\sigma) \\
  &\le \mathcal J_{\mathrm{sat}}(\rho)-\bigl(\psi_{\beta_p,b_0}(1)+\alpha\log(1+\lambda_{0,m})\bigr),
 \end{align*}
 with global minimum attained if and only if \(X^+=X\) \(\rho\)-a.e.\ and \(\mu=\sigma\). Moreover, for any fixed alignment risk (including any fixed imperfectly aligned positive-pair law), \(\sigma\) remains the unique global minimizer over the marginal \(\mu\).
 \item \emph{Coupled InfoNCE residual \eqref{eq:res-obj}:} For \(s^+\le 1\) and \(w_j>0\), \(R(s^+,w)\ge 0\) with \(R(s^+,w)=0\iff s^+=1\), and \(\partial R/\partial s^+=\partial \mathcal L_{\mathrm{InfoNCE}}/\partial s^+\). For every Borel probability law \(\rho\) on \(\sphere\times\sphere\),
 \[
  \lambda\,\E[R(\langle X,X^+\rangle,w)]
  +\alpha c_{m,\beta,\gamma}\,\mathrm{MMD}^2_{w_\beta}(\mu,\sigma)
  \le \mathcal H_{\mathrm{res}}(\rho)-\alpha\log(1+\lambda_{0,m}),
 \]
 with global minimum attained if and only if \(X^+=X\) \(\rho\)-a.e.\ and \(\mu=\sigma\). At perfect alignment (\(s^+=1\)), \(R\equiv 0\) identically and all guarantees of Proposition~\ref{prop:damped} survive unchanged.
 \item \emph{Curvature boundary of \(R\) under fixed imperfect alignment:} Whenever \(s^+<1\) (so \(a=e^{\beta(1-s^+)}>1\)), the map \(S\mapsto \log(1+aS)-\log(1+S)\) has strictly negative second derivative
 \[
  \frac{d^2}{dS^2}\bigl[\log(1+aS)-\log(1+S)\bigr]
  =-\frac{(a-1)\bigl((a+1)+2aS\bigr)}{(1+aS)^2(1+S)^2}<0\qquad(S\ge0).
 \]
 Consequently, unlike additive saturating alignment \eqref{eq:sat-obj}, the coupled residual reintroduces concave Jensen bias in the negative sum away from exact alignment and does not unconditionally guarantee marginal Haar optimality under a fixed strictly imperfect positive channel.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), direct differentiation yields \(\psi'_{\beta_p,b_0}(a)=-\beta_p e^{-\beta_p(a-b_0)}/(1+e^{-\beta_p(a-b_0)})\), whose monotonicity on \(a\le 1\) gives the floor, upper bound, exponential saturation, and strict minimum at \(a=1\). Adding the nonnegative alignment excess to \(\alpha\) times Proposition~\ref{prop:damped} yields the joint MMD stability bound and characterizes equality via \(\langle x,x^+\rangle=1\iff x=x^+\) on \(\sphere\). Fixing the alignment expectation shifts the objective by a constant, preserving \(\sigma\) as the unique marginal minimizer.

In~(2), \(a=e^{\beta(1-s^+)}\ge 1\) and \(S=\sum_{j=1}^M w_j>0\) give \(R(s^+,w)=\log((1+aS)/(1+S))\ge 0\) with equality iff \(a=1\iff s^+=1\); differentiating in \(s^+\) gives \(-\beta aS/(1+aS)=\partial\mathcal L_{\mathrm{InfoNCE}}/\partial s^+\). Combining nonnegativity of \(\E[R]\) with Proposition~\ref{prop:damped} yields both the joint stability bound and the equality characterization (since vanishing of the double integral of the continuous nonnegative function \(R\) on compact \(\sphere\times\sphere\times(\sphere)^M\) forces \(R=0\) \(\rho\otimes\mu^{\otimes M}\)-a.e., hence \(X^+=X\) \(\rho\)-a.e.). Differentiating \(a/(1+aS)-1/(1+S)\) once more yields~(3).
\end{proof}

\subsection{Quantitative scaling and gradient saturation}
\label{sec:quant}

To bridge the population theory of Sections~\ref{orig:section}--\ref{sec:repair} and the optimization experiments in Section~\ref{sec:experiments}, I evaluate the exact single-negative cross-polytope gap, zonal harmonic spectrum, calibration constants, and hard-negative gradient contraction across representative dimensions and temperatures.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{loglogaxis}[
    name=leftplot,
    width=0.44\textwidth,
    height=4.8cm,
    xlabel={Ambient dimension $d$},
    ylabel={Objective gap $\mathcal L_{1,\beta}(\sigma)-\mathcal L_{1,\beta}(\mu_{\mathrm{CP}_d})$},
    xmin=1.8, xmax=150,
    ymin=1.8e-7, ymax=2.2e-5,
    xtick={2,4,8,16,32,64,128},
    xticklabels={2,4,8,16,32,64,128},
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(a) Cross-polytope gap vs.\ Theorem~\ref{thm:cp}},
    legend style={font=\scriptsize, at={(0.03,0.04)}, anchor=south west, fill=white, fill opacity=0.88}
]
\addplot[thick, blue!70!black, mark=*, mark size=1.6pt] coordinates {
(2,8.2259e-6) (3,8.7786e-6) (4,8.2329e-6) (6,6.8643e-6) (8,5.7680e-6)
(12,4.3180e-6) (16,3.4357e-6) (24,2.4321e-6) (32,1.8804e-6)
(48,1.2926e-6) (64,9.8458e-7) (96,6.6666e-7) (128,5.0390e-7)
};
\addlegendentry{Exact gap}
\addplot[thick, red!75!black, dashed, mark=square*, mark size=1.5pt] coordinates {
(2,4.1745e-6) (3,4.4528e-6) (4,4.1745e-6) (6,3.4788e-6) (8,2.9222e-6)
(12,2.1867e-6) (16,1.7394e-6) (24,1.2310e-6) (32,9.5155e-7)
(48,6.5401e-7) (64,4.9810e-7) (96,3.3723e-7) (128,2.5489e-7)
};
\addlegendentry{Proved lower bound}
\end{loglogaxis}

\begin{semilogyaxis}[
    at={(leftplot.east)},
    anchor=west,
    xshift=1.65cm,
    width=0.44\textwidth,
    height=4.8cm,
    xlabel={Hard negatives $r$ ($w_{\mathrm{hard}}=0.85$)},
    ylabel={Gradient survival factor},
    xmin=0, xmax=8,
    ymin=2e-7, ymax=1.5,
    xtick={0,2,4,6,8},
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(b) Saturation ($d=128$, $\beta=10$, $M=256$)},
    legend style={font=\scriptsize, at={(0.03,0.04)}, anchor=south west, fill=white, fill opacity=0.88}
]
\addplot[thick, red!75!black, mark=*, mark size=1.6pt] coordinates {
(0,1.0) (1,0.1611) (2,0.02596) (3,4.182e-3) (4,6.738e-4)
(5,1.086e-4) (6,1.749e-5) (7,2.818e-6) (8,4.540e-7)
};
\addlegendentry{Full $\mathcal P_{256}$}
\addplot[thick, orange!85!black, mark=triangle*, mark size=2.0pt] coordinates {
(0,1.0) (1,0.15) (2,0.0225) (3,3.375e-3) (4,5.063e-4)
(5,7.594e-5) (6,1.139e-5) (7,1.709e-6) (8,1.709e-6)
};
\addlegendentry{Block $m=8$}
\addplot[thick, teal!75!black, mark=square*, mark size=1.5pt] coordinates {
(0,1.0) (1,0.15) (2,0.0225) (3,3.375e-3) (4,3.375e-3)
(5,3.375e-3) (6,3.375e-3) (7,3.375e-3) (8,3.375e-3)
};
\addlegendentry{Block $m=4$}
\addplot[thick, blue!70!black, mark=diamond*, mark size=2.0pt] coordinates {
(0,1.0) (1,0.15) (2,0.15) (3,0.15) (4,0.15)
(5,0.15) (6,0.15) (7,0.15) (8,0.15)
};
\addlegendentry{Block $m=2$}
\end{semilogyaxis}
\end{tikzpicture}
\caption{Quantitative dimensional scaling and gradient-saturation mitigation.
(a)~Exact single-negative cross-polytope gap $\mathcal L_{1,\beta}(\sigma)-\mathcal L_{1,\beta}(\mu_{\mathrm{CP}_d})$ at $\beta=\frac{1}{2}\log 2$ compared with the lower bound $(d-1)\beta^4/[432\,d(d+2)]$ of Theorem~\ref{thm:cp}. Both curves peak at the octahedron ($d=3$) and decay as $\Theta(1/d)$, with the analytic bound within a uniform factor of $1.98$ across $d\in[2,128]$.
(b)~Worst-case gradient contraction factor $(1-\gamma w_{\mathrm{hard}})^{\min(r,\,m-1)}$ when $r$ negatives in a batch reach affinity $w_{\mathrm{hard}}=0.85$ at $d=128$, $\beta=10$, $M=256$ ($\gamma_M\approx 0.987$, $\gamma_m=1$ for $m\in\{2,4,8\}$). Full-batch product pooling contracts exponentially in $r$, whereas calibrated block-product pooling (Corollary~\ref{cor:block}) caps the contraction depth at $m-1$ while preserving unique global Haar optimality and MMD stability.}
\label{fig:quantitative}
\end{figure}

Figure~\ref{fig:quantitative}a compares the exact \(M=1\) gap \(\mathcal L_{1,\beta}(\sigma)-\mathcal L_{1,\beta}(\mu_{\mathrm{CP}_d})\) at \(\beta=\frac{1}{2}\log 2\) against the lower bound \((d-1)\beta^4/[432\,d(d+2)]\) of Theorem~\ref{thm:cp}. Both curves peak at the three-dimensional octahedron (\(d=3\), gap \(8.78\times 10^{-6}\)) and decay as \(\Theta(1/d)\) (down to \(5.04\times 10^{-7}\) at \(d=128\)), with the analytic lower bound tracking the exact value within a uniform factor of \(1.98\) across all \(d\in[2,128]\). Across all tested dimensions, the cross-polytope gap peaks near \(\beta\approx 1.08\)--\(1.10\) and changes sign near \(\beta\approx 1.39\)--\(1.43\). For larger \(\beta\), the first strictly negative zonal harmonic eigenvalue of the \(M=1\) kernel \(h(\cos\theta)\) shifts to higher degree (from \(k=4\) at \(\beta=1\) to \(k=9\) at \(\beta=10\) on \(S^2\), and to \(k=15\) at \(d=128, \beta=10\)) while its magnitude decays rapidly with dimension.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrccccccc@{}}
\toprule
\(d\) & \(\beta\) & \(M\) & \(\lambda_0=Ms_0\) & \(\gamma_M\) & \(C_{\mathrm{MMD}}(\mathcal P_M)\) & Surv.\(\,\mathcal P_M\) & Surv.\(\,\mathcal P_{B,4}\) & Surv.\(\,\mathcal P_{B,2}\) & Damped \(\mathcal P_{B,4,0.5}\) \\
\midrule
3 & 2.0 & 64 & 15.71 & 0.060 & 279.1 & \(8.0\times 10^{-1}\) & \(1.1\times 10^{-1}\) & \(1.0\times 10^{-1}\) & \(1.7\times 10^{-1}\) \\
8 & 5.0 & 64 & 1.711 & 0.371 & 7.35 & \(2.0\times 10^{-1}\) & \(1.0\times 10^{-3}\) & \(1.0\times 10^{-1}\) & \(1.7\times 10^{-1}\) \\
64 & 5.0 & 256 & 2.096 & 0.323 & 9.58 & \(2.5\times 10^{-1}\) & \(1.0\times 10^{-3}\) & \(1.0\times 10^{-1}\) & \(1.7\times 10^{-1}\) \\
128 & 5.0 & 256 & 1.902 & 0.345 & 8.42 & \(2.3\times 10^{-1}\) & \(1.0\times 10^{-3}\) & \(1.0\times 10^{-1}\) & \(1.7\times 10^{-1}\) \\
128 & 10.0 & 256 & 0.0172 & 0.987 & 1.035 & \(1.6\times 10^{-4}\) & \(1.0\times 10^{-3}\) & \(1.0\times 10^{-1}\) & \(1.7\times 10^{-1}\) \\
128 & 14.3 & 256 & \(3.49\times 10^{-4}\) & 1.000 & 1.001 & \(1.0\times 10^{-4}\) & \(1.0\times 10^{-3}\) & \(1.0\times 10^{-1}\) & \(1.7\times 10^{-1}\) \\
\bottomrule
\end{tabular}
\caption{Calibration regimes, MMD stability constant \(C_{\mathrm{MMD}}\) from \eqref{eq:mmd-stab}, and worst-case gradient survival factor \((1-\gamma w_{\mathrm{hard}})^{\min(r,\,m-1)}\) in the presence of \(r=4\) hard negatives at affinity \(w_{\mathrm{hard}}=0.9\). In the unclipped block columns (\(\mathcal P_{B,4},\mathcal P_{B,2}\)), each block uses its own calibration scale \(\gamma_m=\min\{1,(1+ms_0-1/m)^{-1}\}\), which clips to \(\gamma_4=1\) in rows~2--6 (and \(\gamma_2=1\) in all rows; in row~1, \(\gamma_4\approx 0.577\)). Damping to \(\gamma=0.5\) (Proposition~\ref{prop:damped}, rightmost column) avoids this clipping and maintains a uniform survival factor \(0.55^3\approx 0.17\) across all regimes.}
\label{tab:quant}
\end{table}

Writing \(C_{\mathrm{MMD}}(\mathcal P_M):=(1+\lambda_0)(1-\gamma_M s_0)/(1-\gamma_M\lambda_0)\) for the stability prefactor in \eqref{eq:mmd-stab} and \((1-\gamma w_{\mathrm{hard}})^{\min(r,\,m-1)}\) for the worst-case gradient survival factor when \(r\) negatives in a block reach affinity \(w_{\mathrm{hard}}\), Table~\ref{tab:quant} (at \(w_{\mathrm{hard}}=0.9\)) and Figure~\ref{fig:quantitative}b (at \(w_{\mathrm{hard}}=0.85\)) quantify the gradient-saturation regime of the calibrated product. When \(\lambda_0=Ms_0\gtrsim 1\) (moderate inverse temperature, such as \(d=128,\beta=5,M=256\)), full-batch calibration damps \(\gamma_M\approx 0.35\) well below \(1\), leaving a gradient survival factor of \(0.23\) under four hard negatives at \(w_{\mathrm{hard}}=0.9\). By contrast, at sharp temperatures common in deep contrastive learning (\(d=128,\beta=10\) or \(14.3,\; M=256\)), \(\lambda_0\) drops below \(0.02\) and \(\gamma_M\) approaches or clips at \(1\), contracting full-batch gradients by \(10^{-4}\). Unclipped block pooling at \(m=4\) already clips \(\gamma_4=1\) whenever \(4s_0<1/4\) (rows~2--6), exposing it to the \(\varepsilon^7\) near-collapse vanishing of Remark~\ref{rem:collapse}; pairing block pooling with explicit damping \(\gamma=0.5\) (Proposition~\ref{prop:damped}) keeps the survival factor at \(0.17\) across every row while tightening the MMD stability constant to \(C_{\mathrm{MMD}}\approx 1.00\) whenever \(\lambda_{0,m}\ll 1\).

\clearpage
\section{Empirical validation and practical boundaries}
\label{sec:experiments}

The theorems in Sections~\ref{orig:section} and~\ref{sec:repair} characterize exact population expectations under independent negative sampling. To test how these predictions carry over to finite-sample gradient optimization, I examine three regimes of increasing complexity: direct optimization on \(\sphere\) (including near-collapse escape dynamics), visual representation learning on CIFAR-100 \citep{krizhevsky_2009_cifar}, and high-dimensional dense text retrieval on MS~MARCO~v1.1 \citep{bajaj_2016_msmarco}. Experimental protocols, hyperparameters, and reproducibility details are collected in Appendix~\ref{app:exp}.

\subsection{Direct spherical optimization and near-collapse dynamics}
\label{sec:exp-sphere}

I first optimize \(N\) unit vectors directly on \(\sphere\) under exact \(M=2\) empirical expectations (averaging over all \(N^3\) ordered anchor--negative--negative triples of the \(N\)-point empirical law; \(N=64\), three seeds) and under stochastic mini-batch negative sampling on \(S^2\) (\(N=256\), \(\beta=2\), \(M\in\{2,4,8,16,64\}\), three seeds). On \(S^1\) at \(\beta=2\) with \(M=2\) exact negatives, InfoNCE converges to a non-uniform configuration with empirical \(\mathrm{MMD}^2_{w_\beta}=2.31\times 10^{-3}\) and DHEL degrades further to \(1.89\times 10^{-2}\), whereas both KCL and calibrated product pooling \(\mathcal P_2\) reduce \(\mathrm{MMD}^2_{w_\beta}\) to \(1.40\times 10^{-8}\) (five orders of magnitude tighter). The same separation persists under imperfect alignment \(A\sim\mathrm{Unif}[0.5,1]\) on \(S^1\) (\(2.76\times 10^{-3}\) for InfoNCE vs.\ \(4.06\times 10^{-9}\) for \(\mathcal P_2\)) and on \(S^2\) (\(2.53\times 10^{-3}\) vs.\ \(9.08\times 10^{-8}\)). Under stochastic negative sampling on \(S^2\) (Figure~\ref{fig:empirical}a), calibrated product pooling with \(M=4\) negatives (\(\mathrm{MMD}^2=1.20\times 10^{-4}\)) matches InfoNCE at \(M=16\) (\(1.19\times 10^{-4}\))---a \(4\times\) reduction in negative count---while DHEL at \(M=4\) worsens to \(1.08\times 10^{-3}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{loglogaxis}[
    name=leftplot,
    width=0.41\textwidth,
    height=4.8cm,
    xlabel={Negative count $M$},
    ylabel={Empirical $\mathrm{MMD}^2_{w_\beta}(\mu_N,\sigma)$},
    xmin=1.7, xmax=78,
    ymin=2.5e-5, ymax=2.2e-3,
    xtick={2,4,8,16,64},
    xticklabels={2,4,8,16,64},
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(a) Small-$M$ uniformity on $S^2$ ($\beta=2$)},
    legend style={font=\scriptsize, at={(0.03,0.04)}, anchor=south west, fill=white, fill opacity=0.88}
]
\addplot[thick, orange!85!black, mark=triangle*, mark size=2.0pt] coordinates {
(2,1.3549e-3) (4,1.0817e-3) (8,2.4168e-4) (16,1.1431e-4) (64,4.4516e-5)
};
\addlegendentry{DHEL}
\addplot[thick, red!75!black, mark=*, mark size=1.6pt] coordinates {
(2,3.8849e-4) (4,2.4486e-4) (8,1.3075e-4) (16,1.1929e-4) (64,4.4978e-5)
};
\addlegendentry{InfoNCE}
\addplot[thick, gray!70!black, dashed, mark=square*, mark size=1.5pt] coordinates {
(2,1.5827e-4) (4,1.4969e-4) (8,8.3294e-5) (16,7.9281e-5) (64,3.8332e-5)
};
\addlegendentry{KCL}
\addplot[thick, blue!70!black, mark=diamond*, mark size=2.0pt] coordinates {
(2,1.8924e-4) (4,1.1959e-4) (8,9.3675e-5) (16,7.3762e-5) (64,4.0716e-5)
};
\addlegendentry{Cal.\ $\mathcal P_M$}
\addplot[thick, teal!75!black, dotted, mark=o, mark size=1.8pt] coordinates {
(2,1.8924e-4) (4,1.5317e-4) (8,1.0099e-4) (16,7.0598e-5) (64,5.2458e-5)
};
\addlegendentry{Block $m=2$}
\end{loglogaxis}

\begin{loglogaxis}[
    at={(leftplot.east)},
    anchor=west,
    xshift=1.95cm,
    width=0.41\textwidth,
    height=4.8cm,
    xlabel={Collapse perturbation radius $\varepsilon$},
    ylabel={Riemannian $\|\nabla^{S^{d-1}}_x \mathcal L\|_2$ (\texttt{fp64})},
    xmin=7e-5, xmax=1.5e-1,
    ymin=1e-34, ymax=1e3,
    xtick={1e-4,1e-3,1e-2,1e-1},
    grid=major,
    grid style={dashed, gray!30},
    tick label style={font=\footnotesize},
    label style={font=\footnotesize},
    title style={font=\footnotesize},
    title={(b) Near-collapse gradient ($d=128$, $\beta=5$)},
    legend style={font=\scriptsize, at={(0.98,0.04)}, anchor=south east, fill=white, fill opacity=0.88}
]
\addplot[thick, blue!70!black, mark=diamond*, mark size=1.8pt] coordinates {
(1e-4,1.72e-2) (1e-3,1.72e-1) (1e-2,1.72e0) (1e-1,1.85e1)
};
\addlegendentry{Block $m=4,\gamma{=}0.5$ ($\varepsilon^1$)}
\addplot[thick, gray!70!black, dashed, mark=*, mark size=1.4pt] coordinates {
(1e-4,9.93e-4) (1e-3,9.93e-3) (1e-2,9.92e-2) (1e-1,9.77e-1)
};
\addlegendentry{InfoNCE ($\varepsilon^1$)}
\addplot[thick, teal!75!black, mark=square*, mark size=1.5pt] coordinates {
(1e-4,6.85e-9) (1e-3,6.85e-6) (1e-2,6.84e-3) (1e-1,6.20e0)
};
\addlegendentry{Block $m=2,\gamma{=}1$ ($\varepsilon^3$)}
\addplot[thick, orange!85!black, mark=triangle*, mark size=1.9pt] coordinates {
(1e-4,1.74e-23) (1e-3,1.74e-16) (1e-2,1.74e-9) (1e-1,1.47e-2)
};
\addlegendentry{Block $m=4,\gamma{=}1$ ($\varepsilon^7$)}
\addplot[thick, red!75!black, densely dashed, mark=x, mark size=2.0pt] coordinates {
(1e-4,1.11e-32) (1e-3,1.11e-31) (1e-2,1.19e-30) (1e-1,5.65e-27)
};
\addlegendentry{Full $\mathcal P_{62}$ (\texttt{fp32} $0$)}
\end{loglogaxis}
\end{tikzpicture}
\caption{Direct spherical verification and near-collapse gradient taxonomy.
(a)~Stochastic spherical optimization of $N=256$ points on $S^2$ ($\beta=2$, mean over 3 seeds): calibrated product pooling with $M=4$ negatives matches InfoNCE at $M=16$, while DHEL suffers severe finite-$M$ distortion at small $M$.
(b)~Spherical Riemannian gradient norm $\|\nabla^{S^{d-1}}_x\mathcal L\|_2$ in \texttt{fp64} around collapse $x_j=\mathrm{normalize}(u+\varepsilon v_j)$ ($d=128$, $\beta=5$, $M=62$). All smooth losses vanish at $\varepsilon=0$ by tangent projection; near collapse, damped-$\gamma$ block-product pooling ($\gamma=0.5$) restores linear $\Theta(\varepsilon^1)$ repulsion, whereas clipped $\gamma=1$ suffers structural higher-order Hessian vanishing ($\Theta(\varepsilon^{2m-1})$) and full $\mathcal P_{62}$ suffers exponential numerical saturation ($\sim 10^{-31}$, underflowing to exact $0$ in \texttt{fp32}).}
\label{fig:empirical}
\end{figure}

Figure~\ref{fig:empirical}b verifies the near-collapse gradient taxonomy of Remark~\ref{rem:collapse} at \(d=128\), \(\beta=5\), \(M=62\) in both \texttt{fp32} and \texttt{fp64}, paired with dynamic escape tests from perturbation radius \(\varepsilon=10^{-2}\) under an opposing alignment pull (three seeds). Effective representation dimension is measured by RankMe \citep{garrido_2023_rankme}, the exponential entropy of the normalized singular-value spectrum (bounded above by \(d\)). As predicted, every smooth objective has zero Riemannian gradient at \(\varepsilon=0\) by tangent projection, whereas near collapse (\(\varepsilon\in[10^{-4},10^{-1}]\)) the three regimes separate cleanly: InfoNCE, DHEL, KCL, and damped block-product (\(\gamma=0.5\), \(m\in\{2,4\}\)) all display exact linear \(\Theta(\varepsilon)\) repulsion and escape in \(3/3\) runs (damped block-product reaching RankMe \(119.6\)--\(120.0\) vs.\ \(110.7\) for InfoNCE); clipped block-product (\(\gamma=1\)) exhibits structural higher-order vanishing \(\Theta(\varepsilon^3)\) at \(m=2\) (escaping \(3/3\), RankMe \(119.4\)) and \(\Theta(\varepsilon^7)\) at \(m=4\) (escaping in \(0/3\) runs, RankMe \(4.7\)); and full product pooling \(\mathcal P_{62}\) (\(\gamma\approx 0.692\)) remains \(\Theta(\varepsilon)\) at \(\sim 10^{-31}\) in \texttt{fp64} yet underflows to exact zero in \texttt{fp32} (escaping \(0/3\)). The exact same transition appears in a 15-epoch diagnostic run on CIFAR-100 at mini-batch size \(N_{\mathrm{b}}=32\) (\(M=62\), \(\beta=5\)): full \(\mathcal P_{62}\) (\(5.37\%\) top-1, RankMe \(1.05\)) and clipped block pooling with \(m=4, \gamma=1\) (\(6.47\%\), RankMe \(1.07\)) collapse within the first few epochs, whereas damping to \(\gamma=0.5\) restores full-rank learning (\(43.28\%\), RankMe \(53.8\), ahead of InfoNCE at \(40.14\%\)).

\subsection{Small-batch vs.\ large-batch vision pretraining (CIFAR-100)}
\label{sec:exp-cifar}

I next compare five objectives on CIFAR-100 using a CIFAR-adapted ResNet-18 backbone \citep{he_2016_resnet} with a 128-dimensional spherical projection head (\(\beta=5.0\), 40 epochs, frozen linear-probe evaluation over three seeds; Table~\ref{tab:cifar}). Under standard two-view SimCLR pairing, a mini-batch of \(N_{\mathrm{b}}\) images supplies \(M=2N_{\mathrm{b}}-2\) in-batch negatives per view. Whenever \(m\) does not divide \(M\), each anchor's \(M\) negatives are randomly partitioned into \(B=\lfloor M/m\rfloor\) disjoint \(m\)-negative blocks and the \(M\bmod m\) remainder negatives are omitted, which preserves the exact iid population expectation of Corollary~\ref{cor:block} and Proposition~\ref{prop:damped}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccc@{\;\;}cccc@{}}
\toprule
 & \multicolumn{4}{c}{Small batch (\(N_{\mathrm{b}}=32,\; M=62\))} & \multicolumn{4}{c}{Large batch (\(N_{\mathrm{b}}=256,\; M=510\))} \\
\cmidrule(lr){2-5} \cmidrule(lr){6-9}
Objective & Top-1 (\%) & \(\mathrm{MMD}^2\) & RankMe & Time (s) & Top-1 (\%) & \(\mathrm{MMD}^2\) & RankMe & Time (s) \\
\midrule
InfoNCE & \(45.96\pm 0.37\) & \(4.13{\times}10^{-3}\) & \(37.8\) & \(1063\) & \(48.47\pm 0.19\) & \(1.92{\times}10^{-3}\) & \(70.0\) & \(540\) \\
DHEL & \(46.68\pm 0.17\) & \(3.51{\times}10^{-3}\) & \(44.8\) & \(1138\) & \(\mathbf{48.48\pm 0.40}\) & \(1.86{\times}10^{-3}\) & \(71.9\) & \(544\) \\
KCL & \(47.17\pm 0.35\) & \(2.79{\times}10^{-3}\) & \(54.5\) & \(1062\) & \(45.95\pm 1.04\) & \(2.15{\times}10^{-3}\) & \(59.2\) & \(537\) \\
Block \(m{=}2,\gamma{=}0.5\) & \(\mathbf{47.72\pm 0.27}\) & \(2.92{\times}10^{-3}\) & \(54.0\) & \(1108\) & \(45.56\pm 0.78\) & \(2.27{\times}10^{-3}\) & \(55.3\) & \(540\) \\
Block \(m{=}4,\gamma{=}0.5\) & \(47.63\pm 0.41\) & \(2.91{\times}10^{-3}\) & \(54.3\) & \(1100\) & \(46.35\pm 0.95\) & \(2.16{\times}10^{-3}\) & \(58.1\) & \(541\) \\
\bottomrule
\end{tabular}
\caption{CIFAR-100 linear-probe accuracy (mean \(\pm\) sample s.d.\ over 3 seeds), empirical \(\mathrm{MMD}^2_{w_\beta}\), RankMe, and measured GPU wall-clock training time (40 epochs, ResNet-18, \(d=128\), \(\beta=5.0\)). Damped block-product pooling leads at small batch (\(N_{\mathrm{b}}=32\)), whereas softmax hard-negative mining restores InfoNCE and DHEL at large batch (\(N_{\mathrm{b}}=256\)).}
\label{tab:cifar}
\end{table}

Table~\ref{tab:cifar} exhibits a clear batch-size crossover. At small batch size (\(N_{\mathrm{b}}=32, M=62\)), damped calibrated block-product pooling achieves the highest accuracy (\(47.72\%\pm 0.27\%\) for \(m=2\) and \(47.63\%\pm 0.41\%\) for \(m=4\)), outperforming InfoNCE by \(+1.77\) percentage points, DHEL by \(+1.04\) points, and KCL by \(+0.55\) points, while raising RankMe from \(37.8\) to \(54.0\)--\(54.3\) and closing roughly \(70\%\) of InfoNCE's \(8\times\) batch-size gap. At large batch size (\(N_{\mathrm{b}}=256, M=510\)), the ranking reverses: InfoNCE (\(48.47\%\)) and DHEL (\(48.48\%\)) lead KCL (\(45.95\%\)) and damped block-product (\(46.35\%\)) by more than two points. With \(510\) negatives, log-sum-exp normalization concentrates gradients on hard negatives, whereas decoupled linear alignment lacks relative hard-negative weighting. In addition, because \(N_{\mathrm{b}}=32\) performs \(8\times\) as many small optimizer steps per epoch, its measured GPU wall-clock time (\(1100\)s) is roughly twice that of \(N_{\mathrm{b}}=256\) (\(541\)s); reducing the negative count does not automatically reduce training time.

\subsection{High-dimensional dense text retrieval (MS~MARCO)}
\label{sec:exp-retrieval}

To test whether the small-batch vision advantage transfers to a 109.5M-parameter pretrained transformer in high dimension (\(d=768\)), I fine-tune \texttt{bert-base-uncased} \citep{devlin_2019_bert} as a symmetric mean-pooled bi-encoder on \(32{,}768\) query--passage pairs from MS~MARCO~v1.1 and evaluate on a disjoint validation pool of \(1{,}500\) queries against \(12{,}611\) candidate passages using standard top-10 ranking metrics: normalized discounted cumulative gain (nDCG@10) and top-10 recall (R@10). Each mini-batch of \(N_{\mathrm{b}}\) query--passage pairs provides \(M=N_{\mathrm{b}}-1\) in-batch negatives per direction, partitioned into \(\lfloor M/m\rfloor\) disjoint blocks as above. Alongside InfoNCE, DHEL, and KCL, I include two strong retrieval baselines: SigLIP \citep{zhai_2023_siglip} (a pairwise sigmoid contrastive loss with learnable temperature and bias) and Gradient Cache InfoNCE \citep{gao_2021_gradcache} (which virtualizes a \(N_{\mathrm{b}}=256\) batch inside \(c=32\) micro-chunks to cut activation memory without changing gradients). Table~\ref{tab:retrieval} compares all loss families under matched data budgets, reporting measured training-only peak VRAM and wall-clock time.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Objective (MS~MARCO~v1.1 validation, \(d=768\)) & \(N_{\mathrm{b}}\) (\(M\)) & nDCG@10 & R@10 & RankMe & VRAM (GB) & Time (s) \\
\midrule
\multicolumn{7}{@{}l}{\emph{Coupled and pairwise-sigmoid baselines}} \\
Untrained BERT-base & --- & 22.83 & 40.26 & 367.0 & --- & --- \\
InfoNCE (\(\beta=20\)) & 256 (255) & 57.34 & 91.10 & 411.4 & 18.18 & \textbf{113.3} \\
GradCache InfoNCE (\(c=32,\beta=20\)) & 256 (255) & \textbf{57.41} & \textbf{91.96} & 411.9 & \textbf{4.31} & 160.8 \\
InfoNCE (\(\beta=20\)) & 32 (31) & 56.96 & 90.70 & 413.9 & 3.63 & 151.0 \\
SigLIP (init \(\beta=10, b=-10\)) \citep{zhai_2023_siglip} & 32 (31) & 56.91 & 91.48 & 417.2 & 3.63 & 151.3 \\
\midrule
\multicolumn{7}{@{}l}{\emph{Decoupled linear alignment \(\beta(1-s^+)\) (best-tuned \((\beta,\alpha)\) per method)}} \\
DHEL (\(\beta=20\)) & 32 (31) & 52.66 & 83.89 & 415.6 & 3.63 & 151.4 \\
KCL (\(\beta=5,\alpha=200\)) & 32 (31) & 52.51 & 84.00 & 393.6 & 3.63 & 151.4 \\
Damped Block (\(m=4,\gamma=0.5,\beta=10\)) & 32 (31) & 53.19 & 85.51 & 320.4 & 3.63 & 152.3 \\
\midrule
\multicolumn{7}{@{}l}{\emph{Decoupled saturating alignment \eqref{eq:sat-obj} (matched negative gradient scale)}} \\
Sat-KCL (\(\beta=20,b_0=0.70\)) & 32 (31) & 56.19 & 90.42 & 327.8 & 3.63 & 151.4 \\
Sat-Block (\(m=4,\gamma=0.5,\beta=20,b_0=0.70\)) & 32 (31) & 56.02 & 90.34 & 328.5 & 3.63 & 152.2 \\
\midrule
\multicolumn{7}{@{}l}{\emph{Coupled InfoNCE-residual hybrids \eqref{eq:res-obj}, \(N_{\mathrm{b}}=64\) (3 seeds, mean \(\pm\) s.d.)}} \\
InfoNCE (\(\beta=20\)) & 64 (63) & \(57.00\pm 0.16\) & 91.53 & 413.7 & 5.73 & 125.7 \\
Residual-KCL (\(\beta=20,\alpha=20\)) & 64 (63) & \(56.95\pm 0.28\) & 91.54 & 418.1 & 5.73 & 126.8 \\
Residual-Block (\(m=4,\gamma=0.5,\alpha=1\)) & 64 (63) & \(56.96\pm 0.24\) & 91.58 & 413.8 & 5.73 & 127.1 \\
Residual-Block (\(m=4,\gamma=0.5,\alpha=20\)) & 64 (63) & \(57.00\pm 0.16\) & 91.57 & 418.3 & 5.73 & 127.1 \\
\bottomrule
\end{tabular}
\caption{Dense text-retrieval comparison on MS~MARCO~v1.1 validation (\texttt{bert-base-uncased}, \(32{,}768\) training pairs; single seed for \(N_{\mathrm{b}}\in\{32,256\}\), three seeds for \(N_{\mathrm{b}}=64\); bold marks the best overall nDCG@10, R@10, and training time, and the lowest VRAM among \(N_{\mathrm{b}}=256\) runs). Replacing linear alignment with saturating alignment \eqref{eq:sat-obj} and then with the coupled residual \eqref{eq:res-obj} progressively closes the decoupled quality gap, matching InfoNCE without surpassing Gradient Cache.}
\label{tab:retrieval}
\end{table}

In contrast to CIFAR-100, decoupled uniformity objectives underperform substantially on MS~MARCO. Within the linear-alignment family at \(N_{\mathrm{b}}=32\) (reporting each method's best-tuned \((\beta,\alpha)\)), damped block-product (\(53.19\) nDCG@10) improves slightly over DHEL (\(52.66\)) and KCL (\(52.51\)), yet all three trail InfoNCE (\(56.96\)) and SigLIP (\(56.91\)) by \(3.7\)--\(4.4\) nDCG@10 and more than five points in R@10.

Two geometric mechanisms explain this gap. First, unbounded linear alignment \(\beta(1-s^+)\) never saturates: it drives easy positive pairs to mean cosine \(0.81\)--\(0.88\) even when negatives are already isotropic (mean negative cosine \(0.00\), RankMe \(415.6\) on DHEL), whereas InfoNCE and SigLIP settle at mean positive cosine \(0.72\)--\(0.73\) and concentrate gradients on hard query--passage pairs. Replacing linear alignment with the saturating logistic loss \eqref{eq:sat-obj} at matched negative gradient scales confirms this diagnosis directly, lifting both KCL and damped block-product by \(+2.8\) to \(+3.7\) nDCG@10 (to \(56.19\) and \(56.02\)) while leaving roughly a one-point gap to coupled InfoNCE. Second, at \(d=768\) and \(\beta=10\)--\(20\) near isotropy, typical off-diagonal affinities are tiny (\(w_j\approx e^{-10}\approx 4.5\times 10^{-5}\) at \(\beta=10\)), which linearizes \(1-\prod_{j=1}^m(1-\gamma w_j)\approx m\gamma\bar w\) (with block mean \(\bar w=\frac{1}{m}\sum_{j=1}^m w_j\)) so that block-product and KCL coincide to first order (Appendix~\ref{app:exp}).

Adding the nonnegative coupled InfoNCE residual \eqref{eq:res-obj} closes the remaining one-point gap and raises RankMe slightly (from \(413.7\) to \(418.3\) at \(\alpha=20\)). Because single-seed scores around \(57.0\) lie within run-to-run noise, I evaluated the coupled-residual family across three seeds at \(N_{\mathrm{b}}=64\) (where wall-clock time improves over Gradient Cache). Residual-Block (\(57.00\pm 0.16\)), Residual-KCL (\(56.95\pm 0.28\)), and InfoNCE (\(57.00\pm 0.16\)) are statistically indistinguishable, and none improves the quality--memory--time frontier set by Gradient Cache InfoNCE (\(57.41\) nDCG@10, \(4.31\)\,GB peak training VRAM---a \(4.2\times\) reduction over native \(N_{\mathrm{b}}=256\)'s \(18.18\)\,GB---in \(160.8\)s). Overall, finite-negative uniformity repair yields clear empirical gains on spherical energy minimization and small-batch vision pretraining, whereas in high-dimensional pretrained retrieval, alignment coupling and Gradient Cache determine practical performance.

\section{Relation to prior work}
\label{sec:related}

\paragraph{Diagnosis of the 2020 single-negative theorem.}
Since the introduction of InfoNCE \citep{oord_2018} and large-batch contrastive frameworks such as SimCLR \citep{chen_2020_simclr}, Wang and Isola's alignment--uniformity analysis \citep{wang_isola_2020} has served as the standard geometric explanation of contrastive representations on the sphere. Their main result (Theorem~1) characterizes the infinite-negative limit \eqref{eq:limit}, and remains completely valid. A separate finite-negative assertion, however, appears as Theorem~1 in their official ICML~2020 supplement (Section~S-1.2, pp.~8--9) and as Theorem~2 in Appendix~A.2 (pp.~24--25) of arXiv:2005.10242v10 \citep{wang_isola_2020,wang_isola_2022}: under simultaneous realizability of perfect alignment and uniformity, it claims that perfectly aligned uniform encoders minimize \(\mathcal L_{\mathrm{contrastive}}(f;\tau,M)\) at \(M=1\) for every \(\tau>0\).

The first half of that proof—reducing the \(M=1\) objective under perfect alignment to the pairwise energy of \(f(t)=\log(e^{1/\tau}+e^{(2-t)/(2\tau)})\) in the squared-distance variable \(t=\|x-y\|_2^2\)—is correct. The subsequent appeal to Borodachov, Hardin, and Saff's complete-monotonicity criterion \citep{borodachov_2019} (rooted in Schoenberg's characterization of positive-definite spherical kernels \citep{schoenberg_1942}) is not. Writing \(a=1/(2\tau)=\beta/2>0\), the negative derivative of \(f\) is the logistic tail
\[
 r(t)=-f'(t)=\frac{a}{1+e^{at}}=\frac{a}{2}-\frac{a^2}{4}t+\frac{a^4}{48}t^3+O(t^5).
\]
In the cited proof, the \(n\)-th derivative of \(1-(1+e^{-at})^{-1}\) is evaluated as if the argument were linear in \(t\), omitting the chain-rule factors from \(e^{-at}\). In reality \(r'''(0)=a^4/8>0\), so \((-1)^3 r'''(t)<0\) for small \(t>0\), violating complete monotonicity on \((0,\infty)\). Theorem~\ref{thm:cp} turns this proof gap into an explicit quantitative counterexample in every dimension \(d\ge2\), while Theorem~\ref{orig:main} proves strict local nonoptimality of \(\sigma\) for every \(d\ge2\), \(M\ge1\), and \(\beta>0\). The cited finite-negative theorem remains present in the public v10 revision.

\paragraph{Single-batch optima, expected finite-batch losses, and small-batch methods.}
Several works study contrastive optima from complementary angles. For a single fixed mini-batch of size \(M\le d+1\), InfoNCE, SimCLR, DCL, and supervised contrastive objectives are minimized by regular simplex equiangular tight frames (ETFs), mirroring neural collapse \citep{graf_2021,lu_steinerberger_2022,koromilas_2024}. Koromilas et al.~\citep{koromilas_2024} carefully distinguish optimizing a single embedded batch from optimizing its population expectation: their Proposition~4.3 unifies the large-negative asymptotic limits of InfoNCE, SimCLR, and DCL, while their Tables~1--2 and Section~8 highlight that the non-asymptotic optima of expected finite-negative logarithmic losses remain unknown. Their Proposition~6.2 avoids this obstacle by moving to kernel contrastive learning (KCL), whose pairwise energy has a batch-size-independent expectation uniquely minimized by \(\sigma\) (see also their multi-view extension \citep{koromilas_2025}).

Other lines of work address small-batch degradation directly in optimization: Chen et al.~\citep{chen_2022_bias} analyze finite-batch gradient bias in InfoNCE, Yuan et al.~\citep{yuan_2022_sogclr} introduce moving-average global denominator estimators (SogCLR) to approximate the asymptotic objective from small batches, Wang and Liu~\citep{wang_liu_2021} examine the temperature-driven uniformity--tolerance trade-off, and Yeh et al.~\citep{yeh_2022} and Koromilas et al.~\citep{koromilas_2024} remove positive--negative denominator coupling in DCL and DHEL. Theorems~\ref{orig:main} and~\ref{thm:extensions} complement these works by proving that even without sampling correlations, the exact finite-negative expected population losses of aligned InfoNCE, decoupled DHEL, and rotation-invariant imperfectly aligned InfoNCE never have Haar measure as a local minimum.

\paragraph{Positive kernels, similarity diversity, and calibrated product pooling.}
The reciprocal inequality in Lemma~\ref{lem:reciprocal} fits naturally into similarity-based entropy theory. For a compact space with similarity kernel \(W\), the order-zero diversity of \(\mu\) is \(\int (W\mu)^{-1}\,d\mu\); Leinster and Roff \citep[Sections~4, 7--8]{leinster_roff_2021} prove that similarity entropies of all orders share a common maximizing law, which for a homogeneous strictly positive-definite kernel normalized to unit uniform potential is the invariant measure \(\sigma\). The short tensor-expansion proof in Section~\ref{sec:reciprocal} makes the strict positive definiteness and uniqueness self-contained.

Similarly, the algebraic pooling rule \(1-\prod_{i=1}^M(1-p_i)\) is the classical noisy-OR gate, used with Gaussian affinities in multiple-instance learning by Maron and Lozano-P\'erez \citep[Section~2]{maron_lozano_1998}. Because \(w_\beta(x,y)=\exp(-\frac{\beta}{2}\|x-y\|_2^2)\) is a Gaussian kernel on \(\sphere\), the calibrated objective \eqref{eq:productloss} combines noisy-OR pooling with exact scale, amplitude, and offset calibration to retain within-batch negative interactions while guaranteeing global Haar uniqueness, sample-loss containment, \(1\)-Lipschitz log-affinity geometry, and second-order contact with \(\log(1+Ms_\mu(x))\).

\section{Formal verification and reproducibility}
\label{sec:formal}

All main results—Theorems~\ref{orig:main}, \ref{thm:cp}, \ref{thm:extensions}, \ref{thm:repair}, \ref{thm:stability}, and~\ref{thm:hybrids}, together with Corollary~\ref{cor:block} and Proposition~\ref{prop:damped}—are formally verified end-to-end in Lean~4.36.0 with Mathlib (pinned revision \texttt{fc4f59e}) in the accompanying repository under \texttt{lean/}. The formalization uses the canonical normalized spherical surface measure \texttt{sigma} on \texttt{EuclideanSpace} \(\R^d\) and the genuine \((M+1)\)-fold iid product measure \texttt{Measure.pi} without any assumed negative direction or large-batch approximation. Table~\ref{tab:lean} maps each numbered result in this paper to its corresponding Lean declarations.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.56\textwidth}l@{}}
\toprule
Paper result & Lean declaration (see caption for namespace) & Status \\
\midrule
Thm.~\ref{orig:main} (InfoNCE instability) & \texttt{originalSpherePopulation\_strict\_nonminimum} & Verified \\
Thm.~\ref{thm:cp} (\(d\)-dim.\ cross-polytope) & \texttt{crossPolytope\_beats\_haar\_all\_dim}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:cp} (\(S^1\) measurable encoder) & \texttt{explicit\_analytic\_InfoNCE\_counterexample}\(^\dagger\) & Verified \\
Thm.~\ref{thm:extensions}(1) (DHEL instability) & \texttt{dhelSpherePopulation\_strict\_nonminimum}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:extensions}(2) (imperfect align.) & \texttt{imperfectSpherePopulation\_strict\_nonminimum}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:repair} (global uniqueness) & \texttt{calibratedSpherePopulation\_unique} & Verified \\
Thm.~\ref{thm:repair} (Haar minimum value) & \texttt{calibratedSpherePopulation\_haar\_value} & Verified \\
Thm.~\ref{thm:repair} (sample bounds \& geom.) & \texttt{calibratedSphereLoss\_range}, \texttt{calibratedLogLoss\_geometry} & Verified \\
Thm.~\ref{thm:stability} (MMD stability) & \texttt{calibratedSpherePopulation\_mmd\_stability} (\texttt{\_calibrated\_branch})\(^\ddagger\) & Verified \\
Cor.~\ref{cor:block} (block opt.\ \& MMD) & \texttt{calibratedBlockPopulation\_eq}, \texttt{\_unique}, \texttt{\_mmd\_stability}\(^\ddagger\) & Verified \\
Prop.~\ref{prop:damped} (damped-\(\gamma\) floor) & \texttt{damped\_affinity\_factor\_floor}, \texttt{dampedBlockPopulation\_unique}\(^\ddagger\) & Verified \\
Prop.~\ref{prop:damped} (damped-\(\gamma\) MMD) & \texttt{dampedSpherePopulation\_mmd\_stability}, \texttt{dampedBlockPopulation\_mmd\_stability}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:hybrids}(1) (sat.\ align.\ deriv.) & \texttt{saturatingAlignLoss\_hasDerivAt}, \texttt{\_deriv\_bounds}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:hybrids}(1) (sat.\ joint opt.) & \texttt{saturatingDampedBlock\_unique\_joint\_minimizer}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:hybrids}(1) (sat.\ MMD \& fixed) & \texttt{saturatingDampedBlock\_joint\_mmd\_stability}, \texttt{\_fixed\_alignment\_unique}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:hybrids}(2) (residual properties) & \texttt{infonceResidual\_aligned\_zero}, \texttt{\_nonneg\_and\_zero\_iff}, \texttt{\_hasDerivAt\_pos}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:hybrids}(2) (hybrid joint opt.) & \texttt{residualHybrid\_unique\_joint\_minimizer}, \texttt{\_joint\_mmd\_stability}\(^\ddagger\) & Verified \\
Thm.~\ref{thm:hybrids}(3) (residual concavity) & \texttt{infonceResidual\_sum\_second\_deriv\_neg}\(^\ddagger\) & Verified \\
Prop.~\ref{prop:contact} (cubic contact bound) & --- & Paper only \\
\bottomrule
\end{tabular}
\caption{Mapping between numbered results in the manuscript and verified Lean~4.36.0 declarations audited in \texttt{lean/Audit.lean} (32 audited declarations in total, including auxiliary single-product and identity theorems). Unmarked entries lie in namespace \texttt{PalomarChallenge} (\texttt{Solution} library, \texttt{lean/Solution.lean}), \(^\dagger\) in \texttt{InfoNCECounterexample} (\texttt{Counterexample} library, \texttt{lean/InfoNCECounterexampleBridge.lean}), and \(^\ddagger\) in \texttt{InfoNCEHeadline} (\texttt{Extensions} library: \texttt{lean/InfoNCECrossPolytope.lean}, \texttt{lean/InfoNCEGeneralInstability.lean}, and \texttt{lean/InfoNCEStability.lean}). In Theorems~\ref{orig:main} and~\ref{thm:extensions}, strict positivity \(1+f>0\) follows immediately from applying the formal statement at tolerance \(\min(\varepsilon,1)\).}
\label{tab:lean}
\end{table}

Running \texttt{./check.sh} from the repository root builds all Lean libraries (\texttt{Solution}, \texttt{Counterexample}, \texttt{Extensions}, \texttt{Audit}) and executes \texttt{lean/Audit.lean}, confirming that all 32 audited declarations compile without \texttt{sorry} and depend solely on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} (recorded in \texttt{AXIOMS.txt}). Proposition~\ref{prop:contact} and the isotropic sub-Gaussian example in Section~\ref{sec:contact} are proved on paper only. All numerical curves in Section~\ref{sec:quant} are reproduced deterministically via \texttt{scripts/local\_quantitative\_study.py}, and all GPU experiment summaries in Section~\ref{sec:experiments} are archived as JSON under \texttt{scripts/}.

\section{Scope and open questions}
\label{sec:scope}

The theorems in Sections~\ref{orig:section} and~\ref{sec:repair} are distributional statements for independent negative draws with replacement; correlated multi-view mini-batches (where negatives are shared across anchors within a batch) and finite empirical training sets raise separate optimization questions. As Section~\ref{sec:experiments} demonstrates, repairing finite-negative non-uniformity yields clear gains in spherical energy optimization and small-batch vision pretraining (CIFAR-100, batch size \(32\)), but does not by itself improve the quality--compute frontier in large-vocabulary dense text retrieval, where positive--negative alignment coupling and Gradient Cache dominate.

Two mathematical questions remain open. First, what is the actual global minimizer of \(\mathcal L_{M,\beta}(\mu)\) for finite \(M\)? At \(M=1\) and \(\beta\le\frac{1}{2}\log 2\), Theorem~\ref{thm:cp} proves that the \(2d\)-vertex cross-polytope strictly outperforms Haar measure in every dimension \(d\ge2\), while Section~\ref{sec:quant} shows that higher-frequency zonal modes take over at larger \(\beta\). It remains unknown whether global minimizers of \(\mathcal L_{M,\beta}\) are always discrete spherical codes or whether continuous non-uniform minimizers arise at larger \(\beta\) or \(M\). Second, can one construct a finite-negative objective that preserves exact Haar uniqueness under \emph{fixed imperfect alignment} (as additive saturating alignment \eqref{eq:sat-obj} does) while simultaneously retaining relative positive--negative hard-negative weighting (as InfoNCE and \eqref{eq:res-obj} do) without reintroducing concave Jensen bias in the negative sum?

\section*{AI Usage Declaration}
GPT 6.3 Astra (OpenAI) was used substantively for mathematical exploration, proof development, Lean formalization, literature checking, and initial drafting. Gemini 4 Neon reviewed the manuscript and edited the exposition. All mathematical claims, formal proofs, and editorial decisions are the responsibility of the author.

\clearpage
\appendix
\section{Experimental protocol and reproducibility}
\label{app:exp}

All GPU experiments in Section~\ref{sec:experiments} were executed on a single NVIDIA L4 GPU (24\,GB VRAM) in PyTorch with TF32 enabled. Complete numerical outputs for all tables and figures are archived in JSON format under \texttt{scripts/} in the accompanying repository, alongside the deterministic script \texttt{scripts/local\_quantitative\_study.py} for Section~\ref{sec:quant}.

\paragraph{Direct spherical optimization and near-collapse diagnostics (Section~\ref{sec:exp-sphere}).}
Exact \(M=2\) optimization uses \(N=64\) unit vectors initialized uniformly on \(\sphere\) and optimized with Riemannian projected Adam over three seeds; stochastic multi-\(M\) runs use \(N=256\) on \(S^2\) at \(\beta=2\) with \(M\in\{2,4,8,16,64\}\). Near-collapse gradient norms are measured in both \texttt{fp32} and \texttt{fp64} around \(x_j=\mathrm{normalize}(u+\varepsilon v_j)\) at \(d=128\), \(\beta=5\), \(M=62\) for \(\varepsilon\in\{0,10^{-4},10^{-3},10^{-2},10^{-1}\}\); escape trials initialize at \(\varepsilon=10^{-2}\) under a fixed opposing alignment pull across three seeds.

\paragraph{CIFAR-100 visual pretraining (Section~\ref{sec:exp-cifar}).}
ResNet-18 is adapted for \(32\times 32\) images (3\(\times\)3 initial convolution, no initial max-pool) with a two-layer MLP projection head onto \(S^{127}\). Each objective is trained for 40 epochs (\(\beta=5.0\), cosine learning-rate schedule, GPU-vectorized SimCLR augmentations, \texttt{fp16} mixed precision) across three independent seeds at \(N_{\mathrm{b}}=32\) (\(M=62\)) and \(N_{\mathrm{b}}=256\) (\(M=510\)), followed by a frozen linear probe on the backbone representation.

\paragraph{MS~MARCO~v1.1 dense text retrieval (Section~\ref{sec:exp-retrieval}).}
Pretrained \texttt{bert-base-uncased} (109.5M parameters, mean-pooled and \(\ell_2\)-normalized onto \(S^{767}\)) is fine-tuned for one epoch on \(32{,}768\) positive query--passage pairs (\texttt{max\_length} 32 for queries and 128 for passages, \texttt{bfloat16} mixed precision, AdamW with weight decay \(0.01\), \(10\%\) linear warmup and cosine decay, learning rates \(3\times 10^{-5}\) at \(N_{\mathrm{b}}=32\), \(4\times 10^{-5}\) at \(N_{\mathrm{b}}=64\), and \(10^{-4}\) at \(N_{\mathrm{b}}=256\)). Evaluation scores all \(1{,}500\) disjoint MS~MARCO validation queries against the \(12{,}611\) unique candidate passages from those queries. Peak training VRAM is tracked separately from evaluation by resetting CUDA memory statistics after each validation pass. For exact Gradient Cache comparisons, CPU and CUDA dropout RNG states are saved and restored between pass~1 and pass~2 of each micro-chunk; for block-product objectives, random block permutations use a dedicated \texttt{torch.Generator} so that dropout RNG streams remain identical across loss functions.

For saturating alignment \eqref{eq:sat-obj}, normalizing the block-product term by \((m\gamma)^{-1}\) matches the first-order negative gradient scale of KCL as \(w_j\to 0\), and setting \(\alpha=M e^{\beta(1-b_0)}\) matches SigLIP's negative tail scale \(\mathrm{softplus}(\beta s_j-\beta b_0)\approx e^{\beta(1-b_0)}w_j\) (where \(s_j=\langle x,y_j\rangle\) is the \(j\)-th negative cosine similarity). Across five matched \((\beta,b_0)\) pairs at \(N_{\mathrm{b}}=32\), Sat-Block edged out Sat-KCL on \(4/5\) pairs by \(+0.14\) to \(+0.47\) nDCG@10, while \((\beta=20,b_0=0.70)\) (reported in Table~\ref{tab:retrieval}) was the highest-scoring and sole KCL-favored pair. Under linear alignment at \(d=768, \beta=10\), matched \(m\gamma\) sensitivity pairs confirmed the small-affinity linearization \(1-\prod_{j=1}^m(1-\gamma w_j)\approx m\gamma\bar w\) (\(\bar w=\frac{1}{m}\sum_{j=1}^m w_j\)): \((m=2,\gamma=0.5)\) and \((m=4,\gamma=0.25)\) yielded \(52.78\) vs.\ \(52.77\) nDCG@10 (RankMe \(297.7\) vs.\ \(297.9\)), while \((m=8,\gamma=0.5)\) and \((m=4,\gamma=1.0)\) yielded \(53.07\) vs.\ \(53.20\) (RankMe \(343.8\) vs.\ \(343.9\)).

\clearpage
\small
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}